\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.93in,bottom=.98in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,xcolor}
\usepackage{tikz,enumitem}
\definecolor{ink}{HTML}{174965}
\definecolor{sea}{HTML}{006B62}
\definecolor{ochre}{HTML}{A54813}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered,pdfdisplaydoctitle,
 pdfauthor={Peter Bro Miltersen},
 pdftitle={Unilateral and duple rules in cardinal social choice: Two conjectures of Hylland resolved and a converse to Barberà–Bogomolnaia–van der Stel refuted}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,d}
\newcommand{\one}{\mathbf 1}

\newcommand{\Tr}{\mathsf T}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\HH}{\mathbf1^\perp}
\newcommand{\sph}{\mathbb S}
\newcommand{\U}{\mathcal U}
\newcommand{\eps}{\varepsilon}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\setlist[enumerate]{leftmargin=*,label=(\roman*),itemsep=3pt}
\title{\LARGE\bfseries Unilateral and duple rules in cardinal social choice:\\[3pt]
  \Large Two conjectures of Hylland resolved and a converse to\\
  Barberà--Bogomolnaia--van der Stel refuted}
\author{Peter Bro Miltersen\\[2pt]
  \small\href{mailto:peter.bro.miltersen@gmail.com}{\texttt{peter.bro.miltersen@gmail.com}}}
\date{January 1, 2027\vspace{-1.5em}}
\begin{document}
\maketitle
\begin{abstract}
We study strategy-proof probabilistic rules for voters with unrestricted
von Neumann--Morgenstern preferences. With three alternatives and any
finite number $n$ of voters, every such rule agrees almost everywhere
and at every continuity point with a probability mixture of truthful
unilateral rules and truthful votes between pairs of fixed lotteries.
Regrouping gives at most $n$ unilateral rules and three votes between
pairs of pure alternatives. Each of the latter votes admits dominant
strategies, although truthful reporting need not be dominant in each.
This proves Hylland's three-alternative conjecture.

With four alternatives, already for two voters, we construct a continuous,
anonymous, strictly strategy-proof rule outside the pointwise closed
convex hull of truthful unilateral rules and truthful votes between lotteries.
The exclusion holds on every dense set of profiles, in particular on
every set of full measure. Thus the converse to Proposition~1 of
Barberà, Bogomolnaia and van der
Stel (1998) fails even for continuous rules. The separation extends to
any number of alternatives greater than three and any finite electorate
of at least two voters.

We show that an example of Schummer (2002), completed at ties,
refutes Hylland's conjecture on approximate random dictatorship. We also
give a direct counterexample attaining the largest possible distance. For every $\eps>0$ we give an ex ante Pareto-efficient,
$\eps$-strategy-proof rule for two voters and three alternatives
whose outcome at one strict profile is at $\ell^1$ distance two
from every random dictatorship.
\end{abstract}

\section{Introduction}

Gibbard~\cite[Section~4]{G77} showed that when voters rank the alternatives
without ties, every strategy-proof probabilistic rule is a probability mixture of strategy-proof
rules of two simple kinds. A \emph{unilateral} rule depends on the ballot
of a single voter. A \emph{duple} rule always chooses a lottery supported
on a fixed pair of alternatives. Is there a similar decomposition when
voters report utilities and evaluate lotteries by expected utility?
For three alternatives, Hylland~\cite{H} conjectured in 1980 that
every strategy-proof rule agrees almost everywhere with a mixture of
unilateral rules and rules supported on pairs of alternatives. Barberà, Bogomolnaia and van der Stel~\cite{B} proposed
classes of unilateral and duple rules for any number of alternatives and
showed that their mixtures are strategy-proof. They left a full characterization open. Is, conversely, every
strategy-proof rule such a mixture? In this paper we
prove Hylland's conjecture for three alternatives, and we show that the
converse fails for four or more alternatives, already with two voters.

To see what utilities add to rankings, consider a voter who ranks $a$ above
$b$ above $c$. Would she prefer $b$ for certain to a fair lottery between
$a$ and $c$? Her ranking does not tell us. If we give $a$ utility 1, $b$
utility $t$ and $c$ utility 0, her answer depends on whether $t$ is above,
below or equal to $1/2$.

Here is a simple use for this extra information. Take $b$ as the default
and replace it by the lottery if every voter strictly prefers the
lottery. Each voter can safely report her true utilities. The same
holds if we let one voter choose her favorite lottery from a fixed
menu. We can also choose among such procedures by a random draw
independent of the reports. The question is whether we obtain all
strategy-proof rules in this way. Note that the example suggests two
different meanings of a duple for cardinal ballots. The vote is between two
lotteries, but its possible outcomes involve all three pure alternatives.

\paragraph{Two decomposition questions.}
Hylland~\cite[Section~5.3]{H} took as his starting point Gibbard's
analysis of game forms with finite strategy sets~\cite{G78}.
His duples use pairs of \emph{pure alternatives}. For three alternatives
he conjectured that every strategy-proof rule agrees almost everywhere
with a probability mixture of unilaterals and such duples~\cite[p.~33]{H}.

Barberà, Bogomolnaia and van der Stel~\cite[Definitions~1 and~2]{B}
allow a vote between two fixed \emph{lotteries} and require the vote
to be monotone. They also allow other voters to break ties in a
unilateral rule. Their Proposition~1 says that every probability mixture
of their unilateral and duple rules is strategy-proof. Conversely, is every
strategy-proof rule such a mixture? We call this the \emph{Barberà--Bogomolnaia--van der Stel
problem}.\footnote{Section~2 of the 1998 paper is entitled
“Probabilistic social choice functions. Some previous results and a
conjecture”, but no conjecture is stated there. The authors remark on p.~95
that hierarchies of duples, or even of duples and unilaterals, would be
needed to capture all strategy-proof rules based on the principle of a duple.
They give no general definition. Theorem~\ref{four} covers any hierarchy
in which a first voter gets a maximizer from a fixed menu, regardless of
how later stages break ties. It also covers a strategy-proof hierarchy
that starts with a vote between two fixed distinct lotteries $p,q$ and
proceeds to a later stage only if some voter is indifferent between them.
In fact, for a strategy-proof rule it suffices that the final lottery lie
on $[p,q]$ whenever all voters submit the same ballot strictly comparing
$p$ and $q$ (proof of Lemma~\ref{test}).}
In his survey, Barberà~\cite[p.~66]{S} notes that “the converse is not
present” and continues: “Proving that all strategy-proof rules are in that
shape is a hard task.” For three or more alternatives, the 1998 paper
shows that every twice continuously differentiable strategy-proof rule
is a convex combination of unilateral rules~\cite[Proposition~2]{B}.

\paragraph{Three alternatives.}
We prove Hylland's conjecture for every finite electorate
(Theorem~\ref{main}). We first obtain a mixture of truthful unilateral rules and truthful votes between
lotteries. Regrouping gives at most one truthful unilateral rule per
voter and one duple per pair of pure alternatives.

Following Hylland~\cite[pp.~8--9]{H}, we call a rule \emph{straightforward}
if for each voter and each utility vector there is a \emph{dominant
report}, one that is optimal whatever the others report. Each duple
obtained by regrouping is straightforward, although it need not be
truthful. Indeed, requiring truthfulness in every pure duple would rule out
even the vote described above, as we show in Section~\ref{meaning}.

Both representations give the same rule. It agrees with the given
rule almost everywhere and at every continuity point. Thus with three
alternatives every continuous strategy-proof rule on the nonconstant
domain has the first representation at every profile.
We impose no continuity, measurability or efficiency assumption in
the general theorem.

\paragraph{Four alternatives.}
The converse fails even for two voters and a continuous, anonymous,
strictly strategy-proof rule (Theorem~\ref{four}). The example gives every alternative
probability greater than $1/32$. Even on an arbitrary dense set of
profiles it cannot be approximated pointwise by mixtures of truthful
unilateral rules and truthful votes between lotteries. In particular
the obstruction persists if we exclude all ties among pure alternatives.

Yet the same example admits a mixture of two unilaterals and six
straightforward pure duples (Proposition~\ref{eight}). Thus it does not
settle whether Hylland's decomposition extends beyond three alternatives,
and we leave this question open. Corollary~\ref{many} extends the
counterexample to more voters and alternatives.

\paragraph{Approximate random dictatorship.}
A second conjecture of Hylland concerns incentives to misreport
that are small but possibly positive. For at least three alternatives
his Theorem~1 gives a fixed probability mixture of dictatorships under
strategy-proofness and ex post Pareto efficiency. His Theorem~2 gives
a fixed dictator under strategy-proofness and ex ante Pareto
efficiency~\cite[pp.~12 and~16]{H}. He conjectured that if both hypotheses
of Theorem~1 hold up to $\eps$, the rule is uniformly within
$O(\eps)$ of a mixture of dictatorships, and suggested an analogous
assertion for Theorem~2~\cite[p.~52]{H}.

Both assertions fail. This follows from an example of
Schummer~\cite[Example~3]{Sch}, once we complete it at ties.
In that example the $\ell^1$ distance from
every random dictatorship can be arbitrarily close to two, which is the
largest possible distance. We also give a rule attaining distance two
(Theorem~\ref{approx}). At a single strict profile it chooses the
second choice of both voters with certainty, although they have
different first choices.

\paragraph{Organization of the paper.}
Section~\ref{sec:model} contains the definitions. In
Section~\ref{sec:transition} we explain informally why a fourth alternative
makes a difference, and how observations at just twelve profiles can
distinguish our example from every continuous rule of the proposed form.
We prove the decomposition for three alternatives in
Section~\ref{sec:m3-decomposition} and give the counterexample for four
alternatives, with its extensions, in Section~\ref{sec:m4-counterexample}.
Section~\ref{sec:approx-hylland} concerns approximate random dictatorship
and can be read directly after Section~\ref{sec:model}. In
Section~\ref{sec:lean} we describe the formal verification of the results.
Appendix~\ref{local} proves an assertion of Hylland used in the proof for
three alternatives.

\section{Preferences, rules and mixtures}\label{sec:model}

There are $n\ge1$ voters and $m\ge2$ alternatives. Write $\Delta_m$ for
the set of lotteries on the alternatives, $e_j$ for the lottery choosing
$j$ with certainty and $\one$ for the vector of ones. A voter with
utilities $u\in\R^m$ evaluates a lottery $p$ by $u\cdot p$. We call $u$ her
\emph{type}, and we call the vector she reports her \emph{ballot}. There are
no transfers of money. Write
\[
  \U_m=\{u\in\R^m:\max_j u_j>\min_j u_j\}.
\]
Thus $\U_m$ excludes only complete indifference. It is the report domain
in~\cite[p.~92]{B}. Hylland~\cite[pp.~6--9]{H} also admits constant reports. We give the
three-alternative results for both domains and specify the domain in
each statement.

Let $D\subseteq\R^m$ be a set of admissible reports. A \emph{rule} is a
function $F:D^n\to\Delta_m$. It is \emph{strategy-proof}, or \emph{truthful},
if for each voter $i$, every profile $u$ and every report $r_i\in D$,
\begin{equation}\label{ic}
 u_i\cdot F(u_i,u_{-i})\ \ge\ u_i\cdot F(r_i,u_{-i}).
\end{equation}
A strategy-proof rule is \emph{strictly strategy-proof} on $\U_m$ if the
inequality is strict whenever $r_i$ is not of the form
$\alpha u_i+\beta\one$ with $\alpha>0$. This qualification is necessary
since these positive affine transformations preserve all preferences over lotteries. The
definition of truthfulness permits the rule to select different outcomes
among tied maximizers at equivalent reports.

We now define the components of our mixtures. For a truthful unilateral rule
the relevant voter always gets a favorite
lottery from a fixed menu. Indeed, take the range of the rule as the menu
and use~\eqref{ic}. Conversely, selection of a favorite from a fixed menu,
with ties broken using only that voter's report, is truthful.

A \emph{lottery vote} between $P,Q\in\Delta_m$ returns $wP+(1-w)Q$,
where $w\in[0,1]$ is a function of the signs of $u_i\cdot(P-Q)$ and
is nondecreasing in each sign, ordered $-1,0,1$. This is a duple as
in~\cite[Definition~2]{B}. A strict supporter of $P$ obtains the highest
available weight on $P$ by voting sincerely. A strict supporter of $Q$
obtains the lowest, and an indifferent voter has nothing to gain.
We use \emph{pure duple} for any rule supported on a fixed pair of
pure alternatives, as in~\cite[p.~32]{H}. A pure duple need not be
truthful. A rule is \emph{straightforward} if for each voter and each
type there is a report that is optimal whatever the others report.

A mixture uses a probability distribution on rules independent of the
profile. We allow integrals and require measurability in the mixing
variable at each profile. The outcome is the mean of the component
lotteries. The linear inequalities~\eqref{ic} are preserved by mixing.
\emph{Almost everywhere} refers to Lebesgue measure on the space of utility
profiles.

To see why the distinction between the two representations matters,
suppose the draw is announced before voters report. In a mixture of
straightforward rules a voter can then choose a dominant report for
the component drawn. If she has to report before the draw, she must
use the same report in every component. Strategy-proofness of the
mixture says that reporting truthfully maximizes her expected utility
over the draw. A lie that helps in one component may hurt in another.

\section{Why a fourth alternative makes a difference}\label{sec:transition}

Why does adding a fourth alternative make a difference to the
decomposition into truthful votes and unilateral rules? With three
alternatives a voter can confine the comparisons she reverses to a
small neighborhood of a single comparison. With four, even a small change of preference
direction reverses comparisons near every point of a great circle. The following discussion is informal. The proofs in the
next two sections are independent of it.

\paragraph{Which comparisons can a voter reverse?}
Return to the voter from the introduction with utilities $(1,t,0)$ for
$a,b,c$. Moving probability from
the fair lottery between $a$ and $c$ to $b$ changes the lottery in the
direction $(-1,2,-1)$. At $t=1/2$ the voter is indifferent to the
change. In fact, \emph{every} change that leaves her indifferent is a
multiple of this one. Its coordinates must sum to zero and its scalar
product with $(1,1/2,0)$ must vanish.

Now add an alternative $d$ with utility $1/4$. The voter is also
indifferent between $d$ for certain and a fair lottery between $b$
and $c$. She is therefore indifferent to changes in either of the
directions
\[
           (-1,2,-1,0) \qquad\text{and}\qquad (0,1,1,-2)
\]
and to all their linear combinations. If she increases her report
for $b$ slightly, holding the others fixed, she breaks both ties.
Now suppose that her true preferences are very close to these. Can she confine
the comparisons she reverses to an arbitrarily small neighborhood of
the first one?

\paragraph{The geometry of a ballot.}
Call a unit vector $z$ with coordinate sum zero a \emph{transfer}.
A ballot $u$ answers yes if $u\cdot z>0$, no if $u\cdot z<0$ and records
indifference otherwise. The transfers $z$ and $-z$ describe the same
comparison with the sides interchanged. All ballots here are nonconstant.

With three alternatives, the unit transfers form a circle. The voter is
indifferent at two opposite points. By reporting $t$ just above $1/2$
when her true $t$ is just below $1/2$, she reverses her answers on
two arbitrarily short arcs about the comparison we started with. The
same construction works for any comparison by rotating the picture.

With four alternatives, the unit transfers form a sphere. The voter
answers yes on one hemisphere and no on the other. The boundary is a
great circle of indifferences. Tilting this circle changes the answers
in two regions that become narrower as the tilt decreases. However
small the tilt, each region still runs from one intersection of the
two circles to the opposite intersection.

\begin{center}
\begin{minipage}[t]{.475\linewidth}
\centering
\begin{tikzpicture}[scale=1.65,>=stealth]
 \path[use as bounding box] (-1.24,-1.15) rectangle (1.24,1.14);
 \fill[ink!4] (0,0) circle (1);
 \draw[ink,semithick] (0,0) circle (1);
 \draw[ink,densely dashed] (0,-1)--(0,1);
 \draw[sea,densely dashed] (110:1)--(290:1);
 \draw[->,ink,very thick] (0,0)--(0:.82) node[below left,inner sep=2pt] {$u$};
 \draw[->,sea,very thick] (0,0)--(20:.82) node[above left,inner sep=2pt] {$r$};
 \draw[line width=3.4pt,ochre] (90:1) arc (90:110:1);
 \draw[line width=3.4pt,ochre] (270:1) arc (270:290:1);
 \fill[ink] (0,0) circle (.022);
\end{tikzpicture}\par
\small\textbf{Three alternatives.} The true ballot $u$ and the
report $r$ disagree on two short arcs.
\end{minipage}\hfill
\begin{minipage}[t]{.475\linewidth}
\centering
\begin{tikzpicture}[scale=1.65,>=stealth]
 \path[use as bounding box] (-1.24,-1.15) rectangle (1.24,1.14);
 \begin{scope}[rotate=17]
 \fill[ink!4] (0,0) circle (1);
 \fill[ochre!23] (1,0) arc (0:180:1 and .18) arc (180:0:1 and .50);
 \fill[ochre!49] (1,0) arc (0:-180:1 and .18) arc (-180:0:1 and .50);
 \draw[ink,dashed] (1,0) arc (0:180:1 and .18);
 \draw[sea,dashed] (1,0) arc (0:180:1 and .50);
 \draw[ink,thick] (1,0) arc (0:-180:1 and .18);
 \draw[sea,thick] (1,0) arc (0:-180:1 and .50);
 \draw[ink,semithick] (0,0) circle (1);
 \fill[ink] (1,0) circle (.028);
 \fill[ink] (-1,0) circle (.028);
 \end{scope}
\end{tikzpicture}\par
\small\textbf{Four alternatives.} Both shaded regions run
from one intersection to the other.
\end{minipage}
\end{center}

\paragraph{Why a lie can help on some comparisons.}
We now consider a family of rules defined by averaging over comparisons.
For two voters, give each transfer $z$ a score depending on the two
answers. Multiply $z$ by this score, average uniformly over the circle
or sphere, and add the result to the uniform lottery. We choose bounded
measurable scores giving nonnegative probabilities, with opposite scores
at $z$ and $-z$. Ties have measure zero for any fixed ballot.

Suppose each transfer taken separately gives a lottery and its score
is nondecreasing in both answers. Then the rule is a mixture of truthful
votes between the lotteries for the smallest and largest scores.
Does strategy-proofness force the scores to be monotone in this way?

Fix the second ballot. Let $g(z)$ be the increase in the score at $z$
when voter~1 changes her answer from no to yes. At $-z$ both the
switch and the sign of the score are reversed, so $g(-z)=g(z)$.
If her true utilities are $u$ and she reports $r$, her loss in
expected utility is
\[
         \int_{\{z:\,(u\cdot z)(r\cdot z)<0\}}
                     |u\cdot z|\,g(z)\dd\sigma(z),
\]
where $\sigma$ is uniform probability on the circle or sphere. Indeed,
on a switch from yes to no she loses $(u\cdot z)g(z)$, and on a
switch from no to yes she loses $-(u\cdot z)g(z)$.

With three alternatives, a voter can reverse her answers on any short
arc and its opposite. If $g$ were negative throughout the arc, she
would gain by lying. In fact, strategy-proofness implies $g\ge0$ almost
everywhere.\footnote{Write $g$ in angular coordinates.
At a Lebesgue point $\theta$ of $g$, take a ballot indifferent there and
reverse the answers from $\theta$ to $\theta+h$ and on the opposite
arc. Up to a positive factor the loss is $\int_0^h\sin(t)g(\theta+t)\dd t
=g(\theta)h^2/2+o(h^2)$ as $h\downarrow0$. A negative value of
$g(\theta)$ is therefore impossible.} In Section~\ref{sec:m3-decomposition} we obtain
the positive decomposition result for arbitrary rules, without
assuming a formula in terms of scores.

With four alternatives, a voter who gains on a small patch of the sphere
may lose on the rest of the two regions in the picture. Thus a rule may be
strategy-proof even if some scores decrease. To construct such a rule, the
difficulty is to make the losses outweigh the gains for \emph{every} change of
preference the voter might report and every ballot of the other voter.

\paragraph{What can we learn by observing the lotteries?}
Suppose we have constructed such a rule. We must also show that it has no
other representation as a mixture of the proposed kind. A negative score
increment alone proves little. Suppose the scores
ignore voter~2. If the rule is strategy-proof, it is a truthful
unilateral rule whatever the signs of $g$. We need to measure how
voter~2 influences the effect of voter~1's report.

Consider one truthful vote between two lotteries. Leave ties aside
for the moment. When voter~1 switches from no to yes, let the increase
in the probability of the yes lottery be $a$ if voter~2 votes yes
and $b$ if she votes no. Both $a$ and $b$ are nonnegative.
Give voter~2 three possible ballots whose utility vectors sum to zero.
On every strict comparison the three answers must split two to one.
Reversing the three ballots interchanges the majority and the minority.
Thus the two total increases, in some order, are
\[
                         2a+b\qquad\text{and}\qquad a+2b .
\]
Neither can exceed twice the other, since $2(a+2b)-(2a+b)=3b\ge0$
and similarly with $a$ and $b$ interchanged.

To put all the votes in common units, let voter~1 raise her reported
utilities for two alternatives by the same amount and lower the other
two by that amount. Record the increase in the probability of choosing
one of the first two alternatives. Whenever her answer changes, she
switches toward the lottery giving that pair more probability. Thus
both totals for this vote acquire the same nonnegative factor. A
truthful unilateral rule contributes equally to both totals, so the
bound survives mixing.

Our construction uses the three ballots twice, first to define the rule and
then to test it. We choose them so that around the equator of the sphere their majority changes sides six
times. We make voter~1's influence greater when voter~2 agrees with this
majority. No single ballot can follow all six changes, since it can
switch sides at most twice. But by taking the three ballots together
and then reversing them we can detect the extra influence.

We observe just twelve lotteries, two ballots of voter~1 paired with
six of voter~2. Section~\ref{test-section} proves the bound even for a
continuous rule agreeing with a mixture only on a dense set, allowing
ties in its components. Our ratio is $793/395=2+3/395$. That small
excess over two rules out every such mixture.

\section{A decomposition for three alternatives}\label{sec:m3-decomposition}

We show that every strategy-proof rule for three alternatives agrees
almost everywhere and at every continuity point with a single rule
having both decompositions described in the introduction. We use the
\emph{direction} of a nonconstant ballot, obtained by subtracting
the mean of its entries and dividing the result by its Euclidean length.

\begin{theorem}[Three alternatives]\label{main}
Let $D=\R^3$ or $D=\U_3$ and let $F:D^n\to\Delta_3$ be strategy-proof.
There is a rule $G$ on the same domain with both of the following
representations.
\begin{enumerate}
\item $G$ is a probability mixture of truthful unilateral rules and
lottery votes. Each unilateral rule can use a compact menu and a fixed
order for breaking ties.
\item $G$ is a probability mixture of at most $n$ truthful unilateral
rules and at most three straightforward pure duples.
\end{enumerate}
There is a countable set of directions $E$ such that $F(u)=G(u)$
whenever the reports are nonconstant and their directions avoid $E$.
Furthermore, $F(u)=G(u)$ at every continuity point of $F$.
\end{theorem}

Thus agreement holds almost everywhere both for numerical reports and
for ballots normalized to directions with angular measure. In particular
a continuous strategy-proof rule on $\U_3^n$ has both representations
everywhere.
On that domain the components we construct in part~(i) belong to the
classes of~\cite[Definitions~1 and~2]{B}. Part~(ii) proves Hylland's
conjecture, with a bound of five components for two voters.

\paragraph{Why agreement can fail at ties.}
The original rule $F$ need not itself admit the representation in part~(i).
Consider two voters and let voter~1 choose between $a$ and $b$. If she
reports a tie, choose $a$ when the common utility is at most one. If it
exceeds one, let voter~2 choose between $a$ and $b$, breaking any remaining
tie in favor of $a$. This rule is strategy-proof. Voter~1 always gets a
favorite of the two, and voter~2 either gets a favorite or has no influence.

Now let voter~1 change her ballot from $(1,1,0)$ to $(2,2,0)$. The
probability of $b$ rises from zero to one if voter~2 prefers $b$ to $a$,
but stays zero if she prefers $a$ to $b$. In a mixture as in part~(i)
the effect of this rescaling would be independent of voter~2's ballot.
Every lottery comparison is unchanged, so only voter~1's unilateral rules
can respond, and they depend on her ballot alone.

Here we can take $G$ to be the unilateral rule that always breaks
voter~1's ties in favor of $a$. The two rules can differ only where
voter~1 is indifferent between $a$ and $b$, and there $F$ is discontinuous.

\paragraph{Organization of the proof.}
In Section~\ref{meaning} we give an example showing why the pure duples in
part~(ii) cannot in general be truthful. The rest of the section contains the
proof of the theorem, which proceeds as follows.

First, in Section~\ref{angular}, the incentive inequalities determine
the direction of each small move of the lottery when one voter changes her
ballot, even when the lottery changes by a jump. Second, in
Section~\ref{sec:others}, we show that, away from ties on the comparison in
question, the size of the move depends on each other voter only through her
vote on that comparison (Lemma~\ref{cells}). Third, in
Sections~\ref{sec:assemble}--\ref{lottery}, we assemble these moves
into truthful votes between lotteries, leaving a separate menu for each
voter. This gives a mixture as in part~(i). In Section~\ref{agreement} we show
where it agrees with the original rule. Finally, in
Section~\ref{regroup}, we regroup the lottery votes into pure duples to obtain
part~(ii).

\subsection{Pure duples need not be truthful}\label{meaning}

Return to the vote from the introduction. Take two voters and choose $P=(1/2,0,1/2)$ if both strictly prefer it to
$Q=e_b$ and choose $Q$ otherwise. This vote is truthful. We show that it does not agree almost everywhere with any
mixture of unilateral rules and truthful pure duples. With scores
$(1,t,0)$ both voters rank $a>b>c$ for $0<t<1$, but each prefers $P$
exactly when $t<1/2$. Choose one value on each side of $1/2$ for each voter. This gives
the table
\[
 \begin{array}{c|cc}
     &\text{low}&\text{high}\\\hline
 \text{low}&P&Q\\
 \text{high}&Q&Q
 \end{array}
 \qquad\text{with alternating sum }P-Q\ne0 .
\]
Here the alternating sum adds the diagonal entries and subtracts the
off-diagonal ones. Any unilateral term has zero alternating sum. Any truthful pure duple
is constant throughout this ranking region, since each voter strictly
prefers the same endpoint throughout and must obtain its highest
attainable probability given the others. Consequently no mixture of unilaterals and truthful pure
duples can give this table. Almost-everywhere agreement would also
lead to a contradiction. Choose the four individual reports in small
open neighborhoods of the indicated types, preserving all strict
comparisons. Almost every such choice would give agreement at all
four corners by Fubini.

The vote is, however, a mixture of straightforward pure duples. Toss a fair coin to decide whether to use the
pair $a,b$ or the pair $c,b$. Choose the first member of the selected
pair if both voters favor $P$ over $Q$, and $b$ otherwise. In either
component a voter can report support for $P$ if she prefers the first
member to $b$, and for $Q$ otherwise. This is a dominant report. The
mixture gives the desired lottery at every profile. In the $a,b$ component a voter
of type $(1,3/4,0)$ wants to vote for $P$ whenever the other voter does,
whereas her true report votes for $Q$. Thus this component is not
truthful. In Section~\ref{regroup} we regroup arbitrary lottery votes in a
similar way.

\subsection{The effect of one voter's report}\label{angular}

How much can a voter move the lottery by changing her ballot?
Name the alternatives $a,b,c$. For the moment suppose the voter
strictly prefers $a$ to $c$. Give $a$ score 1 and $c$ score 0.
The voter has only one more number to report, the score $t$ of $b$.
At this ballot she is indifferent to a transfer of probability
in the direction
\[
             v(t)=(-t,1,t-1).
\]
For example, at $t=1/2$ she is willing to trade equal amounts of
$a$ and $c$ for twice that amount of $b$. There is only one such
direction of transfer, up to scale and sign.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \filldraw[fill=ink!7,draw=ink,semithick] (-1.68,-.18) -- (.295,.96) -- (-1.68,2.10) -- cycle;
 \draw[ink!65,dashed] (-.78,.05) -- (-.78,1.87);
 \fill[ink] (-.78,.43) circle (1.7pt) node[left] {$Q$};
 \draw[ink,very thick,->] (-.78,.43) -- (-.78,1.49);
 \fill[ink] (-.78,1.49) circle (1.7pt) node[left] {$P$};
 \draw[->,thick] (-.78,.96) -- (.78,.96) node[right] {$x_+(t)$};
 \node[anchor=east,ink] at (-.81,.96) {$v(t)$};
 \node at (-.69,-.45) {Lotteries};
 \begin{scope}[shift={(5,.98)}]
 \fill[ink!14] (0,0) -- (0:1.04) arc (0:180:1.04) -- cycle;
 \draw[ink,semithick] (0,0) circle (1.04);
 \draw[ink,dashed] (-1.13,0) -- (1.13,0);
 \draw[->,thick] (0,0) -- (1.04,0) node[right] {$x_+(t)$};
 \draw[->,very thick,ink] (0,0) -- (0,1.04);
 \node[anchor=east] at (-1.08,.56) {Prefer $P$};
 \node[anchor=east] at (-1.08,-.55) {Prefer $Q$};
 \node at (0,-1.43) {Voter directions};
 \end{scope}
\end{tikzpicture}
\end{center}

\noindent
Here the horizontal arrow is the voter's direction in the plane
of zero-sum vectors. The difference $P-Q$ points along $v(t)$.
All voters in the upper half of the circle prefer $P$.

To include voters who prefer $c$ to $a$ we use two families of ballots
\[
       x_e(t)=e(1,t,0),\qquad e\in\{-1,1\},\quad t\in\R.
\]
We call $e$ the orientation and $t$ the slope. The two remaining
directions have representatives $y_\pm=\pm(0,1,0)$. We call the ballots $x_e(t)$ \emph{canonical}. We work with these
particular ballots, since we have no reason to assume that $F$
selects the same lottery at every numerical representation of a
preference.

\paragraph{One voter at a time.}
Fix all other ballots. Write $p(t)$ for the lottery chosen when
voter $i$ reports $x_e(t)$, and put $U(t)=e p_a(t)$,
$W(t)=e p_b(t)$. The incentive constraints for $l<r$ are
\begin{equation}\label{edge}
 l\big(W(r)-W(l)\big)\le U(l)-U(r)
      \le r\big(W(r)-W(l)\big).
\end{equation}
In particular $W$ is nondecreasing. Its jumps are allowed and its
value at a jump may be anywhere between the two limits. Put
$\mu((l,r])=W(r+)-W(l+)$, defining a finite positive Stieltjes measure. As the next formula shows, it measures the size of the moves in the
directions $v(t)$.

At continuity points $l,r$ of $W$ we have
\begin{equation}\label{tangent}
             p(r)-p(l)=e\int_{(l,r]}v(t)\dd\mu(t).
\end{equation}
Indeed, $U(t+)=U(t)+t(W(t)-W(t+))$ by~\eqref{edge}. The two
right limits again satisfy~\eqref{edge}. Thus $U(l+)-U(r+)$
and $\int_{(l,r]}t\dd\mu(t)$ lie between the same two bounds,
$l\mu((l,r])$ and $r\mu((l,r])$. Bisect the interval $d$ times and
add. The error is at most $2^{-d}(r-l)\mu((l,r])$, so the quantities
are equal. This proves the formula for $a$. The formula for $b$ is
the definition of $\mu$, and the probabilities sum to one.
Applying the formula for $a$ on $(-r,0]$ and $(0,r]$ with right
limits also gives $\int |t|\dd\mu(t)\le4$.

We record a useful consequence of the same two incentive inequalities.
Write $L_t(p)=p_a+t p_b$. Then
\begin{equation}\label{projection}
 |L_t(p(z))-L_t(p(t))|\le |z-t|\,|p_b(z)-p_b(t)|.
\end{equation}
Thus $z\mapsto L_t(p(z))$ is continuous at $z=t$, even if the lottery $p$
jumps there. At a continuity point of $p_b$
the function $t\mapsto L_t(p(t))$ has derivative $p_b(t)$.

\subsection{The effect of the other voters' reports}\label{sec:others}

If other voters can affect how much voter $i$ moves the lottery, what does
the rule need to know about them? The vote cast by a report $u$ on the
transfer $v(t)$ depends on the sign of
\[
       u\cdot v(t)=(u_b-u_c)-t(u_a-u_c).
\]
Two ballots are particularly useful. The ballot $y_+$ always favors
the transfer and $y_-$ always opposes it. We call these the anchor
ballots. Write $p_i^e(t,s)$ for the outcome when voter $i$ reports
$x_e(t)$ and every other voter $j$ reports $y_{s_j}$, where
$s\in\{-1,1\}^n$. The entry $s_i$ is immaterial. Write $\Delta_j$
for the value at $s_j=1$ minus the value at $s_j=-1$, keeping the
other signs fixed.

The next lemma gives the amount of probability moved at each comparison.
It also relates two apparently different quantities. The change in
voter $i$'s influence when voter $j$ switches sides must equal the change
in voter $j$'s influence when voter $i$ switches sides.

\begin{lemma}[Size of the moves]\label{cells}
There are a finite measure $\nu$ on $\R$, a countable set $E$
containing all its atoms, and nonnegative measurable functions
$a_i^e(t,s)$ independent of $s_i$, integrable also with weight
$|t|$, with the following properties.
Suppose voter $i$ changes her report from $x_e(l)$ to $x_e(r)$,
where $l<r$ and $l,r\notin E$. If each other voter $j$ strictly
votes $s_j$ at both ends, the change in the lottery is
\begin{equation}\label{density}
             e\int_{(l,r]}v(t)a_i^e(t,s)\dd\nu(t).
\end{equation}
For every $t,s$, distinct $i,j$ and both choices of $e,f$,
\begin{equation}\label{same}
              \Delta_j a_i^e(t,s)=\Delta_i a_j^f(t,s).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Replacing the other ballots.}
The strict comparisons persist throughout $[l,r]$ by linearity.
Move one other ballot $u_j$ along the straight segment to $y_{s_j}$.
At every point of this segment and for every $t\in[l,r]$ the comparison
is still strict. In particular no ballot on the segment is constant,
and its direction can never equal or oppose that of $x_e(t)$.
Hylland's local separability assertion, proved in Appendix~\ref{local},
says precisely that this replacement leaves voter $i$'s increment
unchanged. Repeat for every other voter. This reduces the first
claim to~\eqref{tangent} for the finitely many functions $p_i^e$.

\emph{Consistency when two voters meet.}
Fix the anchor ballots of all voters other than $i,j$ and let these
two report $x_e(z)$ and $x_f(w)$. Suppress the fixed signs, writing
$p_i^e(z,f)$ when voter $j$ has anchor sign $f$, and similarly for
$p_j^f$. The outcome has the form
\[
 \begin{cases}
 p_i^e(z,f)+p_j^f(w,-e)+C, & z<w,\\
 p_i^e(z,-f)+p_j^f(w,e)+C',& w<z.
 \end{cases}
\]
Indeed, if $z<w$, voter $j$ votes $f$ on $v(z)$ and voter $i$ votes
$-e$ on $v(w)$. By the replacement argument, subtracting the first
two terms leaves a vector unchanged by any horizontal or vertical
move within $z<w$. Any two points there can be joined by such moves.
The same reasoning applies to $w<z$.

The two formulas need not agree as lotteries on the diagonal.
But for every $t$ their values under $L_t$ agree at $z=w=t$.
To see this, hold $z=t$ and approach $w=t$ from either side,
using~\eqref{projection} for the actual outcome and the corresponding
anchor outcome. Differentiate this scalar identity at any common
continuity point of the four $b$-probabilities. The derivative rule
following~\eqref{projection} gives
\[
 f\Delta_j(p_i^e)_b(t)-e\Delta_i(p_j^f)_b(t)=C'_b-C_b .
\]
Multiply by $ef$. The resulting identity for the signed probabilities
$W$ holds off a countable set, hence everywhere for their right limits.
Taking increments now gives
$\Delta_j\mu_i^e=\Delta_i\mu_j^f$ for the corresponding Stieltjes
measures.

Take $\nu$ to be the sum of all the anchor measures and $E$ the
union of its atoms and all discontinuity sets of the anchor functions
$W$. Each set is countable. The Radon--Nikodym derivatives
$a_i^e=d\mu_i^e/d\nu$ have the required integrability by the
first moment bound. The measure identities give~\eqref{same}
almost everywhere. Set all coefficients to zero on a common
measurable null set where any identity or finiteness condition fails.
\end{proof}

\subsection{Constructing the lottery votes}\label{sec:assemble}

We now use the coefficients of Lemma~\ref{cells} to construct a vote on each
transfer $v(t)$. We begin with an example. Consider two voters at a fixed slope $t$, and measure all coefficients
for one orientation in units of $1/100$. Suppose the coefficients
in Lemma~\ref{cells} for voter~1 are 3 and 5 according as voter~2
opposes or favors the move $v(t)$. Suppose those for voter~2 are 1 and
3. The left table gives the increases when a voter changes her sign
from $-$ to $+$. The right table gives levels with precisely these
increases, starting at zero.
\[
 \begin{array}{c|cc}
     &\multicolumn{2}{c}{\text{Other voter's sign}}\\
     & - & +\\\hline
  a_1 & 3 & 5\\
  a_2 & 1 & 3
 \end{array}
 \qquad\qquad
 \begin{array}{c|cc}
     &\multicolumn{2}{c}{\text{Voter 2}}\\
  \text{Voter 1} & - & +\\\hline
     - & 0 & 1\\
     + & 3 & 6
 \end{array}
\]
Of the 6 units, 3 can be assigned to voter~1 alone and 1 to voter~2
alone. The remaining 2 are added only when both vote in favor. What
makes the table possible is that the two paths from the upper left
to the lower right give the same total, $3+3=1+5$. This is just the equality in~\eqref{same}.

In general, fix $t$ and for each voter $i$ set
\[
 b_i^e(t)=\min_s a_i^e(t,s),\qquad
 r_i(t,s)=a_i^e(t,s)-b_i^e(t).
\]
The first term measures how much the voter can move the lottery
regardless of what anyone else says. It will go into a unilateral
rule. Why does the second term have no superscript $e$?
By~\eqref{same}, changing any other sign has the same effect on
$a_i^+$ and $a_i^-$. Their difference is constant across the cube
of signs, so subtracting their respective minima gives the same answer.

Start a table $Q_t$ at zero when all voters oppose the transfer.
To obtain its entry at $s$, change the required signs one by one,
adding $r_i(t,s')$ when voter $i$ changes her sign at the
current vector $s'$. Interchanging two
successive changes leaves the sum unaltered by~\eqref{same}.
Thus the table is well defined, nondecreasing and measurable in $t$.
Its maximum $M_t$ is bounded by the sum of the finitely many
coefficients. In particular $(1+|t|)M_t$ is integrable.

Give a voter sign $+$ if she strictly favors the transfer and sign
$-$ otherwise. Let $s(t,u)$ be the resulting vector of signs.
Consider the contribution
\[
 B(u)=\int v(t)Q_t(s(t,u))\dd\nu(t).
\]
It has coordinate sum zero. At each $t$, truthful reporting gives
a voter the best available point on the segment from $0$ to $M_tv(t)$,
given the other reports. Integration preserves this property of
truthfulness. We will turn the segments into pairs of lotteries below.

It remains to describe the rest of the rule. Put $H=F-B$. For a move as in Lemma~\ref{cells} only comparisons
between $l$ and $r$ can change. Indeed $x_e(z)\cdot v(t)=e(z-t)$.
Hence the increment of $B$ has exactly the form~\eqref{density} with
$r_i$ in place of $a_i^e$. The two endpoints have measure zero.
The increment of $H$ is therefore
\begin{equation}\label{floor}
                  e\int_{(l,r]} v(t)b_i^e(t)\dd\nu(t),
\end{equation}
independently of the other voters.

\subsection{Reports with crossing slopes}\label{sec:crossing}

Lemma~\ref{cells} gives~\eqref{floor} only on intervals where voter~$i$'s
slope crosses no other voter's slope. In this section we show that a crossing introduces no further interaction.
We first measure each voter's
contribution to $H$ with all the others reporting the anchor ballot
$y_-$. Put
\[
 U_i^e(t)=H(y_-,\ldots,x_e(t),\ldots,y_-)-e_c,
\]
with $x_e(t)$ in position $i$. Each $U_i^e$ has coordinate sum zero
and satisfies~\eqref{floor} on every interval with endpoints outside
$E$. With the orientation fixed, truthful reporting is optimal
when both the true and the reported slopes lie outside $E$.
Indeed, for $l,r\notin E$ and $l<r$, the gain at slope $z$
from increasing the report from $l$ to $r$ is
$\int_{(l,r]}(z-t)b_i^e(t)\dd\nu(t)$, nonnegative at $z=r$ and
nonpositive at $z=l$.

Fix the orientations $e=(e_i)_i$ and subtract $\sum_i U_i^{e_i}(t_i)$
from $H$ at the corresponding ballots. Call the remainder $K$.
We claim that $K$ is constant on profiles of distinct slopes outside
$E$. It is unchanged when one slope moves without crossing another.
Suppose voter $i$ moves from $l$ to $r$ and exactly one other voter
$j$ has a slope in $(l,r)$. Move $j$'s slope to any $z\in(l,r)$
outside $E$ and distinct from the slopes of the other voters. Since no
other slope lies in $(l,r)$, this crosses nothing and does not change $K$
at either endpoint of $i$'s move. Thus the difference $d$ between the two
endpoint values is independent of $z$.

Now approach $z$ with voter $i$'s slope from either side. On each
side $K$ is constant at slopes outside $E$. Its value under $L_z$
is continuous at $z$ by~\eqref{projection}, applied separately to
the bounded truthful rules $F$ and $B$, including their anchor
restrictions. We conclude that $d_a+zd_b=0$. Two choices of $z$
force $d_a=d_b=0$, and $d_c=0$ since $K$ has constant coordinate sum.
Split longer moves between successive crossings. To connect two
profiles, move first to a fresh set of distinct slopes disjoint from
both profiles and then to the target, one voter at a time. This
proves the claim. Consequently, at these profiles,
\begin{equation}\label{orientation}
             F=B+T(e)+\sum_i U_i^{e_i}(t_i)
\end{equation}
for a table $T$ of vectors of coordinate sum one.

\subsection{The vote between \texorpdfstring{$a$ and $c$}{a and c}}\label{sec:orientation}

One comparison is still missing. A vote between $a$ and $c$ would
be invisible in~\eqref{floor}, since the voter never reverses this
comparison by changing $t$ alone. We shall recover this last vote
from $T$.

\paragraph{Truthfulness across the two orientations.}
Fix a voter $i$ and the other orientations $e_{-i}$. For $\sigma=\pm1$
write
\[
           V^\sigma(t)=U_i^\sigma(t)+T(\sigma,e_{-i}).
\]
We claim that the voter chooses optimally from the two families
together, at all slopes outside $E$. Fix distinct slopes outside
$E$ for the other voters. By~\eqref{orientation} their presence adds
to $V^\sigma(t)$ a constant and the term $B^\sigma(t)$ from the
lottery votes. The resulting rule is truthful whenever the moving
slope avoids $E$ and the finitely many fixed slopes.

Compare $x_+(R)$ and $x_-(-R)$, avoiding these exceptions. These
ballots have the same second coordinate. For the difference $d$
of the two outcomes of $F$, in this order, the two incentive
constraints give
\[
                         d_a\ge |R d_b|.
\]
As $R\to+\infty$ or $R\to-\infty$, the difference
$B^+(R)-B^-(-R)$ tends to zero. Indeed, at every fixed comparison
the two reports eventually vote alike, and the integrable bound
on $M_t v(t)$ allows dominated convergence. The inequality also shows
that $d_b$ tends to zero, since $d_a$ is bounded. Thus for each fixed $s$,
\[
 \liminf L_s\big(V^+(R)-V^-(-R)\big)\ge0
\]
at either end, along the allowed values of $R$.

For $t\le s\le z$, take $R$ large and negative. By~\eqref{floor},
\[
       L_s(V^+(t))\ge L_s(V^+(R)),\qquad
       L_s(V^-(-R))\ge L_s(V^-(z)).
\]
For $z\le s\le t$ the same inequalities hold for $R$ large and
positive. Hence $L_s(V^+(t))\ge L_s(V^-(z))$ in either case.
Taking $s=t$ and $s=z$ gives the two desired incentive constraints.
Only $R$ and $-R$ had to avoid the fixed slopes.

\paragraph{Recovering the last vote.}
The same comparison shows that $V^+_b(R)-V^-_b(-R)$ tends to zero.
Repeat it with two different choices of $e_{-i}$ and subtract,
using the same sequence of $R$'s. The $U_i$ terms cancel, showing
that $\Delta_i T_b$ is independent of the other orientations.

For each $i$ choose the other orientations $q^i$ minimizing
$\Delta_i T_a$. Give voter $i$ the unilateral term
\[
 W_i^\sigma(t)=U_i^\sigma(t)+T(\sigma,q^i)-T(-,q^i).
\]
The term has sum zero and the preceding argument proves truthfulness
across both orientations. What is left of $T$ after these translations?
On each edge of the cube its $b$-coordinate is unchanged and its
$a$-coordinate is nondecreasing. Its coordinate sum is one.
It is therefore $C+(e_a-e_c)P(e)$ for a constant vector $C$ and
a nondecreasing table $P$ vanishing at unanimous opposition.
This is the missing vote between $a$ and $c$.

\subsection{Normalizing the terms to lotteries}\label{lottery}

We have obtained a sum of signed vectors. So far it agrees with $F$
at the canonical profiles with distinct slopes outside $E$. We must define the terms for all ballots. We then show that by moving
constants between the terms we can make each of them a nonnegative multiple of
a lottery, with total mass one.

\paragraph{Completing the menus.}
For each voter take the closure of the range of $W_i^\sigma(t)$
over both orientations and $t\notin E$. This set is compact by
boundedness. The incentive inequalities show that the indicated
choice maximizes the voter's utility over this menu. Use a fixed
well-order on the menu to choose among maximizers for any report.
Such an order may be chosen so that every set of maximizers has a first
element, since every nonempty set does.

For each orientation, only countably many slopes can have two
distinct maximizers. Indeed, any two such points differ in the
$b$-coordinate, since their coordinate sums and their utilities
agree. The open intervals between the smallest and largest signed
$b$-coordinates of maximizers at different slopes are disjoint
by~\eqref{edge}. Each nonempty interval contains a rational.
Enlarge $E$ by these countably many slopes for all voters.
The selector agrees with the prescribed choice off $E$ and is
continuous at every report with a unique maximizer, by compactness.

In the last vote give voter $i$ sign $+$ exactly when $u_{ia}>u_{ic}$.
Use the same strict convention for all the votes in $B$. Denote
by $G$ the sum of the completed unilateral terms, the votes and $C$.
The sum of its coordinates is one. It is bounded, satisfies the
incentive inequalities and is unchanged by positive affine
transformations of individual ballots.

\paragraph{The probability constraints.}
First we show that $G$ is nonnegative everywhere. Fix a coordinate
$j$. Choose a profile $y$ with each ballot arbitrarily close to
$-e_j$ at which $G$ is nonnegative. Such profiles are dense, since
we have agreement on the indicated canonical profiles and may
rescale and shift the ballots for $G$. Starting at an arbitrary
profile, change the ballots one at a time to those of $y$.
At each change the new type weakly prefers the new outcome.
If the ballots in $y$ are within $\delta$ of $-e_j$, boundedness
therefore implies that coordinate $j$ increases by at most
$O(\delta)$ at each change. Its original value is at least
$-O(n\delta)$. Let $\delta$ tend to zero.

Now subtract from each menu and from each segment separately the
vector of its coordinatewise minima. Add all the subtracted vectors
to $C$, integrating in the case of the segments. The adjusted
constant is nonnegative. In fact its $j$-coordinate is precisely
$G_j(-e_j,\ldots,-e_j)$. At these ballots each menu selects a
minimizer in coordinate $j$, and each vote selects the endpoint
minimizing the same coordinate, or is constant there.

We can now normalize. Distribute the adjusted constant equally among the unilateral terms.
Each resulting term has nonnegative coordinates and a total mass
independent of the reports. Divide each term of positive mass by its
mass, and take this mass as its mixing weight or density. The masses
sum or integrate to one. The endpoints of each normalized segment
differ by a positive multiple of its original transfer vector, so
the comparisons used by the vote are exactly the comparisons of
these endpoints. The weight on the endpoint favored by voters with
sign $+$ is the table entry divided by the maximum entry. The score,
the coordinatewise minima and the resulting lotteries are measurable
in the mixing variable for each profile. This gives the representation
of $G$ in part~(i).

\subsection{Agreement with the original rule}\label{agreement}

It remains to show that $F$ and $G$ agree where Theorem~\ref{main} claims.

Exclude the two directions with $a$ and $c$ tied and both directions
at every slope in $E$. This is a countable set of directions. At
profiles avoiding it the menus and the last vote are continuous.
For the integral of the votes, each ballot is indifferent at only
one slope and that slope is not an atom. Dominated convergence
proves continuity of $G$ at every such profile.

\paragraph{Noncanonical ballots.}
So far we know that $F$ and $G$ agree at certain canonical ballots. The
rule $F$ may treat other representatives of the same preferences
differently, so a further argument is needed. Fix an actual profile $u$ of
nonconstant reports avoiding the excluded directions. Let $w\in\R^3$. For
small $\eps>0$, choose ballots
\[
           y_i=u_i+\eps w+O(\eps^2)
\]
which are positive affine transformations of canonical ballots of
distinct slopes outside $E$. This is possible by density. Change
the actual reports one at a time to the corresponding \emph{canonical}
ballots. If the change in the outcome under $F$ is $d$, the two
incentive inequalities give $u_i\cdot d\le0\le y_i\cdot d$, since
$y_i$ represents the same preference as the new ballot.
Thus $w\cdot d\ge-O(\eps)$ by boundedness. At the final canonical
profile $F$ agrees with $G$, which in turn has the same value at $y$.
Summing and using continuity of $G$ at $u$ gives
\[
                       w\cdot(G(u)-F(u))\ge0 .
\]
This holds for every $w$, proving equality.

\paragraph{Continuity points.}
Finally let $u$ be any continuity point of $F$, possibly with
constant reports. Choose $y$ as above, with directions avoiding the
excluded set. We have just shown that
$G(y)=F(y)$. Apply the same argument to $G$, moving to the actual
ballots $y_i$, and use continuity of $F$ at $u$ to obtain
$w\cdot(F(u)-G(u))\ge0$ for every $w$. This proves the remaining
agreement assertion.

\subsection{Regrouping into pure duples}\label{regroup}

We now derive part~(ii) from the mixture $G$ of part~(i), whose endpoints
and weights are measurable in the mixing variable. We can implement a vote
between $P$ and $Q$ by first setting aside the probability they
have in common.
Put
$C_j=\min(P_j,Q_j)$ and $\tau=1-\sum_j C_j$.
If $\tau>0$, write $P=C+\tau P'$ and $Q=C+\tau Q'$.
The lotteries $P',Q'$ have disjoint supports. For the residual
probability $\tau$, draw one alternative from each of $P',Q'$
independently, and apply the original voting weight to this pair.
Indeed,
\[
 wP+(1-w)Q
  = C+\tau\sum_{j,k}P'_jQ'_k\big(w e_j+(1-w)e_k\big).
\]
The term $C$ is independent of reports. If $\tau=0$ it is the entire
lottery. Group all the variable terms of the integral by their unordered
pair $\{j,k\}$ and divide each nonzero group by its total mass.
There are at most three such groups. Group the unilateral terms by voter,
placing any constant lottery in voter~1's group. An average of truthful
unilateral rules for one voter is itself truthful and unilateral. This proves the claimed
count. All operations on endpoints are measurable.

Each grouped duple admits dominant strategies. A voter who prefers
$j$ to $k$ can report $e_j-e_k$. In every term involving this pair,
that report strictly favors the original endpoint contributing $j$,
because the residual supports are disjoint. It therefore maximizes the
chance of $j$ in every such term. The reverse report works for the
opposite preference, and all reports work at indifference.

The regrouping preserves the lottery at every profile and proves part~(ii).
This completes the proof of Theorem~\ref{main}.
\hfill$\square$

\section{A counterexample for four alternatives}\label{sec:m4-counterexample}

In this section we construct a strategy-proof rule for four alternatives that
is not a mixture of truthful unilateral rules and lottery votes. We can
allow considerable freedom in the way the components handle ties and still
obtain a counterexample. Therefore we use the following two classes on a
product domain $D^n$. Together they contain all the truthful unilateral
rules and lottery votes of Section~\ref{sec:model}.

\begin{enumerate}
\item In a \emph{menu rule} one fixed voter, the \emph{priority voter}, always
gets a maximizer of her utility from a fixed nonempty menu. Any selection among maximizers is allowed,
even one depending on all reports. This includes the hierarchical
unilateral rules of~\cite[Definition~1]{B}, as well as some rules
manipulable by the other voters.
\item A \emph{segment rule} is strategy-proof and there are two fixed
distinct lotteries $p,q$ such that the outcome lies on $[p,q]$ whenever
all voters strictly compare $p$ and $q$. This includes every lottery vote
with distinct endpoints.
\end{enumerate}

We write $\mathcal K(D,n)$ for the union of the two classes. All incentive
requirements on a component refer only to reports in $D$. Given a set
$E\subseteq D^n$, we take the closed convex hull of the restrictions
to $E$ in the topology of pointwise convergence. Membership means that
on every finite subset of $E$ one can approximate all the specified
lotteries to arbitrary accuracy by the same finite mixture. Only the
lotteries are approximated. Each segment rule must be strategy-proof
and each menu rule must give the priority voter a maximizer.
We turn to approximate incentives in Section~\ref{sec:approx-hylland}.

\begin{theorem}[Four alternatives]\label{four}
There exists a continuous, anonymous, strictly strategy-proof rule
$P:\U_4^2\to\Delta_4$ assigning every alternative probability greater
than $1/32$. For any dense $D\subseteq\U_4$ and any dense $E\subseteq D^2$,
\[
   P|_E\ \notin\
   \overline{\operatorname{conv}}\{K|_E:K\in\mathcal K(D,2)\}.
\]
In particular no probability mixture of these components agrees with
$P$ almost everywhere, even when the components need only be defined
on the domain of strict rankings.
\end{theorem}

A voter with a strict ranking of all alternatives can still be indifferent
between two lotteries. Thus deleting pure ties alone would not dispose
of the problem of ties in an integral of lottery votes. The proof will
deal with all such comparisons simultaneously.

The proof proceeds as follows. In Sections~\ref{guide-test}
and~\ref{test-section} we derive an inequality satisfied by every continuous
mixture. It expresses the bound of two from Section~\ref{sec:transition} in
terms of observable changes in probabilities. In Section~\ref{guide-rule} we
construct the rule, and in Section~\ref{exact-ratio} we show that it violates
the inequality. In Section~\ref{guide-truth} we prove that the rule is
strictly strategy-proof, by showing that the losses from a false report
outweigh the gains. The last two subsections contain the decomposition into
straightforward components and the extension to more voters and
alternatives.

\subsection{The idea of the test}\label{guide-test}

We first present the test in the special case used for the
counterexample. Call the four alternatives $A,B,C,D$ for the moment. We
observe the
probability $p_A+p_B$ of choosing one of the first two. Consider the
following change in voter~1's report.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Voter 1 & $A$ & $B$ & $C$ & $D$\\
\midrule
Initial utilities & $1/2$ & $-1/2$ & $-1/2$ & $1/2$\\
Change in utilities & $+1/14$ & $+1/14$ & $-1/14$ & $-1/14$\\
\bottomrule
\end{tabular}
\end{center}
Holding voter~2's report fixed, call the change in $p_A+p_B$ the
\emph{response}. Strategy-proofness makes the response nonnegative.
With the initial utilities, voter~1 must weakly prefer the old lottery.
With the new utilities, she must weakly prefer the new one. The sum
of the two gains from reporting truthfully is one seventh of the response.

Give voter~2 three possible reports, chosen so that the utilities they
assign to each alternative sum to zero. Measure the average response.
Then reverse all three reports by multiplying the utilities by $-1$ and
measure the average again. Voter~1 makes exactly the same change both
times. Pairing two ballots of voter~1 with six of voter~2 gives the
twelve profiles.

For a segment rule suppose first that all comparisons are strict.
As in Section~\ref{sec:transition}, the three ballots split two to
one. Call the endpoint favored twice $p$. For a fixed report of
voter~1, any two reports of voter~2 favoring $p$ must give $p$ the
same weight. Otherwise the type receiving less could imitate the one
receiving more. The same holds for the other endpoint. There are
therefore only two possible responses, $a$ and $b$, now measured in
units of the probability of choosing $A$ or $B$.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Voter 2 & Three responses (up to order) & Total\\
\midrule
Original reports & $a,\ a,\ b$ & $2a+b$\\
Reversed reports & $b,\ b,\ a$ & $a+2b$\\
\bottomrule
\end{tabular}
\end{center}
Since $a,b\ge0$, the first total is at most twice the second. For a
menu with unique choices the response is constant if voter~1 chooses,
and zero if voter~2 chooses. The bound is preserved by averaging,
provided the indicated strictness and uniqueness conditions hold almost
surely in the mixture.

\paragraph{Why the qualification about ties matters.}
Let voter~2 choose a favorite from $A,B,C$. Let voter~1 break ties,
with any remaining tie resolved in the fixed order $C,B,A$.
Take voter~2's three reports to be
\[
 (-2,1,1,0),\qquad (4,0,-4,0),\qquad (-2,-1,3,0).
\]
At the first report, voter~2 ties $B$ and $C$ for best. Voter~1's
change switches the outcome from $C$ to $B$. At the other two reports
and at all three reversed reports, voter~2 has a unique favorite on the
menu. Thus the original total is one and the reversed total is zero.
The rule is a truthful hierarchical menu. It is discontinuous at the
tie. In proving the bound we shall use continuity of the rule being
represented, while allowing its components to be discontinuous.

\paragraph{A continuous violation.}
Here are the responses of our four-alternative rule in percentage
points, rounded to four decimal places. The columns correspond to the
three reports specified in Section~\ref{guide-rule}.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Voter 2 & First & Second & Third & Mean\\
\midrule
Original reports & $0.6870$ & $1.4088$ & $1.4088$ & $\mathbf{1.1682}$\\
Reversed reports & $1.0631$ & $0.3413$ & $0.3413$ & $\mathbf{0.5819}$\\
\bottomrule
\end{tabular}
\end{center}
The first mean exceeds twice the second by a small amount. We compute
their ratio exactly in Section~\ref{exact-ratio}.

\subsection{The twelve-profile inequality}\label{test-section}

We prove the bound in a form that also applies to larger electorates.
Give all voters other than voter~1 the same report. For a rule $G$
on $\U_m^n$ abbreviate $G(X,Y,\ldots,Y)$ to $G[X,Y]$. Fix reports
$X_0,X_1,Y_0,Y_1,Y_2$ in $\U_m$ with $\sum_jY_j=0$. Define
\begin{align}
 W&=X_1-X_0,\qquad
 D_G(Y)=W\cdot\big(G[X_1,Y]-G[X_0,Y]\big),\notag\\
 T(G)&=\sum_{j=0}^2\big(2D_G(-Y_j)-D_G(Y_j)\big).\label{test-formula}
\end{align}
In the preceding example $D_G$ is one seventh of the response. For a
truthful rule it is the sum of the two gains from truthful reporting by
voter~1. We call the quantities $D_G(\pm Y_j)$ the \emph{projected differences} of
$G$. The assertion that the first mean is at most twice the second
is $T(G)\ge0$.

\begin{lemma}[Twelve-profile inequality]\label{test}
Let $n\ge2$, let $D$ be dense in $\U_m$ and let $E$ be dense in $D^n$.
Suppose $G$ is continuous at the twelve profiles in~\eqref{test-formula}
and agrees on $E$ with a mixture of rules in $\mathcal K(D,n)$.
Then $T(G)\ge0$.
\end{lemma}
\begin{proof}
The components may have different ties. We use a single sequence of
perturbations for all of them. For each fixed component we will obtain
the inequality in the limit and then integrate.

\emph{Segment rules at ties.}
For a strategy-proof rule it suffices to check membership in $[p,q]$
at unanimous profiles $(v,\ldots,v)$ with $v\in D$ strictly comparing
$p$ and $q$. Indeed, if some outcome were outside the segment, an open
set of utility vectors would strictly prefer it to both endpoints by
separation. By density choose such a $v$ in $D$ strictly comparing
$p$ and $q$. Starting at the profile giving that outcome, replace the
reports by $v$ one at a time. Strategy-proofness says that each change
weakly increases $v$-utility. Yet the final lottery lies on $[p,q]$,
a contradiction.

At profiles with strict comparisons, the weight of $p$ depends only on
the signs of the comparisons and is nondecreasing in each sign. Indeed,
fixing the other reports, every strict supporter must obtain the
maximum available weight and every strict opponent the minimum.
Change one report at a time to obtain the assertion for entire sign
vectors. Both signs are available in $D$.

\emph{The perturbation.}
To handle the possibly different ties of all components, take a sequence
$\delta\downarrow0$ and perturb the test by
\[
 X_i\longmapsto X_i+\delta W,\qquad
 Y_j\longmapsto Y_j+\delta t_j W,\qquad (t_0,t_1,t_2)=(1,1,-2).
\]
In the reversed experiment use the same perturbed $X_i$ and the
negatives of the perturbed $Y_j$. This preserves both the difference $W$
and the zero sum. Now choose a profile in $E$ within $\delta^2$ of each
perturbed profile, independently for each of the twelve choices. In
computing the test on these profiles keep $W$ fixed. The choices need not
have any reports in common. Below, \emph{nominal} refers to the perturbed
profiles before they are replaced by profiles in $E$.

\emph{Segment components.}
Fix a segment component and write $d=p-q$. If $W\cdot d=0$, all its
projected differences vanish. Otherwise every nominal perturbed
comparison is eventually strict, with a stable sign and with gap at
least a positive constant times $\delta$ in absolute value. Thus the
errors of order $\delta^2$ leave the signs unchanged. All copies of
the second ballot have the same sign, and the three signs split two to
one. The change in the first voter's nominal gap is $W\cdot d$, so
monotonicity makes each projected difference nonnegative. The calculation
in Section~\ref{guide-test} now applies to the two possible differences.

\emph{Menu components.}
For a menu component replace the menu by its closure. If its priority
voter reports $b+\delta sW+O(\delta^2)$ with $s\ne0$, every cluster
point of the chosen lottery $p_\delta$ maximizes $b$ on this compact
menu. For every $b$-maximizer $q$, optimality gives
\[
 \delta s W\cdot(p_\delta-q)\ge b\cdot(q-p_\delta)-C\delta^2
 \ge -C\delta^2 .
\]
Thus $W\cdot p_\delta$ tends to the largest $W$-value among the
$b$-maximizers if $s>0$, and the smallest if $s<0$. With priority
for voter~1 all six differences have a common limit, nonnegative
by optimality at $X_0$ and $X_1$. With any other priority they tend to
zero. This argument permits arbitrary choices among tied maximizers.

\emph{Taking the limit.}
The tests are uniformly bounded. Bounded convergence in the mixing
variable gives a nonnegative limit. The outcomes of the mixture agree
with $G$ on the chosen profiles, so continuity at the original twelve
profiles identifies the limit with $T(G)$.
\end{proof}

The lemma concerns exact mixtures. The next one shows that nothing is
gained by passing to limits of mixtures.

\begin{lemma}[Limits of mixtures]\label{hull}
For $D,E$ as in Lemma~\ref{test}, the pointwise closed convex hull
of the restrictions of $\mathcal K(D,n)$ to $E$ consists exactly of
the restrictions of probability mixtures of these rules.
\end{lemma}
\begin{proof}
The space of rules $\Delta_m^{D^n}$ is compact Hausdorff in the product
topology. For a fixed priority voter $i$ the menu condition on $K$ is
equivalent to the closed conditions
\[
 u_i\cdot K(u)\ge u_i\cdot K(v)\qquad (u,v\in D^n),
\]
since one may take the range as the menu. By the first part of the proof
of Lemma~\ref{test}, for segment rules we can impose membership in
$[p,q]$ everywhere. This and the incentive constraints are closed
conditions on $(K,p,q)$, allowing $p=q$. Projecting away the endpoints
gives a compact set. Collapsed segments add only constants, already
menu rules. Thus $\mathcal K(D,n)$ is compact.

Regular Borel probability measures on this compact space form a
weak-star compact set by the Riesz representation theorem and the
Banach--Alaoglu theorem. Taking the mean lottery at each profile of
$E$ is continuous in this topology, since evaluation at a fixed profile
is continuous. The image is therefore compact and convex and contains
all finite mixtures. Conversely, for any mixture, even one measurable
only at each profile separately, its values on finitely many profiles
belong to the convex hull of the corresponding vectors of outcomes.
Indeed, the closure of that hull contains them by separation, and the
hull is itself compact, since the set of outcome vectors is the
continuous image of the compact space $\mathcal K(D,n)$ in a
finite-dimensional space. This gives the reverse inclusion.
\end{proof}

Together the lemmas show that a strict violation by a continuous rule
suffices. Some finite subset of any dense $E$ will witness the
exclusion. The twelve profiles used to compute $T$ need not themselves
belong to $E$.

\subsection{Construction of the rule}\label{guide-rule}

We now specialize to $m=4$, $n=2$. A change in the probabilities of
the four alternatives has coordinate sum zero. Use the orthonormal
basis of this three-dimensional space given by the columns of the
isometry $J:\R^3\to\HH\subset\R^4$,
\[
 Jb=\tfrac12(1,1,-1,-1),\quad Jd=\tfrac12(1,-1,1,-1),\quad
 Je=\tfrac12(1,-1,-1,1),
\]
where $b,d,e$ are the standard basis vectors in $\R^3$, with $e$
vertical. For a ballot $u$, the reduced utility $x=J^\Tr u$ tells
us how the voter evaluates each transfer. Moving probability in the
direction $Jz$ raises her utility precisely when $x\cdot z>0$.
On the unit sphere $\sph^2$ the moves she favors form a hemisphere.

For the test take $X_i=Jx_i$ and $Y_j=Ja_j$, where
\begin{align*}
 &x_0=e,\qquad x_1=e+w,\qquad w=tb,\qquad t=1/7,\\
 &a_0=b,\qquad a_1=(-b+\sqrt3\,d)/2,\qquad a_2=(-b-\sqrt3\,d)/2.
\end{align*}
This is the change in voter~1's report in Section~\ref{guide-test}.
We have $W=Jw$, so $W\cdot p=t(p_A+p_B-1/2)$.
The three possible reports of voter~2 are horizontal directions spaced
$120^\circ$ apart. We use them also in defining the rule.

For each move $z\in\sph^2$ put
\[
 S(z)=\sum_{j=0}^2\sgn(a_j\cdot z),\qquad
 k(z)=\big(1-(e\cdot z)^2\big)S(z),
\]
with $\sgn(0)=0$. Since $\sum_j a_j=0$, the sum $S$ gives the majority
sign. In particular $|S|\le1$ and $S^2=1$ almost everywhere.

\begin{center}
\begin{minipage}{.39\linewidth}
\centering
\begin{tikzpicture}[scale=1.84,>=stealth]
 \foreach \a in {0,120,240}{
   \fill[ochre!14] (0,0)--(\a-30:1) arc (\a-30:\a+30:1)--cycle;
   \fill[sea!13] (0,0)--(\a+30:1) arc (\a+30:\a+90:1)--cycle;
 }
 \foreach \a in {30,90,...,330} \draw[gray!75,densely dashed] (0,0)--(\a:1);
 \draw[ink,thin] (0,0) circle (1);
 \foreach \a in {0,120,240}{
   \draw[->,ink,very thick] (0,0)--(\a:1.13);
   \node[text=ochre] at (\a+15:.76) {$\boldsymbol{-}$};
   \node[text=sea] at (\a+60:.75) {$\boldsymbol{+}$};
 }
 \node[right,ink] at (0:1.16) {$a_0$};
 \node[above left,ink,inner sep=1pt] at (120:1.18) {$a_1$};
 \node[below left,ink,inner sep=1pt] at (240:1.18) {$a_2$};
 \fill[ink] (0,0) circle (.034);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.58\linewidth}
\textbf{The majority sign $S(z)$.} Look down on the sphere from above.
The arrows are the three reference reports of voter~2. For each move $z$,
ask which way a majority of those reports would vote. For a move to the
right, only $a_0$ votes yes, so the sign is negative. Turn the move
$60^\circ$ counterclockwise and both $a_0$ and $a_1$ vote yes. The
majority sign alternates six times around the circle.
\end{minipage}
\end{center}

\paragraph{How the votes determine the lottery.}
For actual reports $u,v$ let $x=J^\Tr u$ and $y=J^\Tr v$. Write
$s_1=\sgn(x\cdot z)$ and $s_2=\sgn(y\cdot z)$. Give the move $z$ the score
\[
  \underbrace{0.99(s_1+s_2)}_{\text{individual votes}}
  \;+\;
  \underbrace{k(z)s_1s_2}_{\text{interaction}} .
\]
Multiply each move by its score and average over the sphere. Starting
with equal chances for the four alternatives, add one eighth of this
average in the coordinates given by $J$. To write the rule explicitly,
let $\sigma$ be uniform probability on $\sph^2$, put $c=99/200$ and
write $\hat x=x/\|x\|$ for $x\ne0$. Then
\begin{equation}\label{rule}
\begin{aligned}
 F(x,y)&=c(\hat x+\hat y)+
 \int_{\sph^2}z\,k(z)\sgn(x\cdot z)\sgn(y\cdot z)\dd\sigma(z),\\
 P(u,v)&=\tfrac14\mathbf1+\tfrac18 JF(x,y).
\end{aligned}
\end{equation}
Indeed, $2c=0.99$ and
$\int z\,\sgn(x\cdot z)\dd\sigma(z)=\hat x/2$ by symmetry and
$\E|\hat x\cdot z|=1/2$. The entries of $P$ sum to one.
Since $\|F\|\le 2c+1<2$ and each row of $J$ has norm $\sqrt3/2$,
every entry exceeds $1/4-\sqrt3/8>1/32$. The rule is anonymous
and invariant under positive affine changes of either report. It is
continuous by dominated convergence, since each comparison vanishes only
on a null great circle.

\paragraph{Why use the majority sign?}
For almost every $z$, two reference reports vote one way and one votes
the other. Hence the sum of the three votes $s_2$ in our first experiment
is $S(z)$. In the second it is $-S(z)$. The sign built into the rule
stays fixed. Multiplying by it gives $+1$ in the first experiment and
$-1$ in the second.

Whenever voter~1 switches her vote, she switches toward the side giving
more probability to $A$ and $B$ together. Thus, on average, the interaction
reinforces the response in the first experiment and weakens it in the
second. The individual votes give the same response in both.

How should we choose the coefficient of $s_1+s_2$? Increasing it
rewards honesty but adds the same amount to both means. We shall
see that at $0.995$ the ratio is exactly two. At $0.99$ the ratio
exceeds two, yet there is still room to prove strict strategy-proofness.

\subsection{The rule violates the inequality}\label{exact-ratio}

\begin{lemma}[Value of the test]\label{value}
For the rule \eqref{rule}, $\displaystyle T(P)=-\frac{3}{22400\sqrt{50}}<0$.
\end{lemma}
\begin{proof}
For any unit vector $u$ let $\rho=u\cdot e$. We claim that
\begin{equation}\label{moment}
 L(u):=\int_{\sph^2} z\big(1-(e\cdot z)^2\big)\sgn(u\cdot z)\dd\sigma(z)
 =\frac{(3+\rho^2)u-2\rho e}{8}.
\end{equation}
Indeed, $Z=u\cdot z$ is uniform on $[-1,1]$ and, conditionally on $Z$,
$z-Zu$ is uniform on the perpendicular circle of radius $\sqrt{1-Z^2}$.
For any unit transverse coordinate $R$ this gives
\[
 \E |Z|=\tfrac12,\qquad \E |Z|^3=\tfrac14,\qquad
 \E[|Z|R^2]=\tfrac12\E[|Z|(1-Z^2)]=\tfrac18.
\]
Write $e=\rho u+\sqrt{1-\rho^2}\,v$ with $v$ a perpendicular unit vector
and take $R=v\cdot z$. Expanding $(e\cdot z)^2$ gives the $u$ component
of $L$ as $1/2-\rho^2/4-(1-\rho^2)/8$ and its $v$ component as
$-2\rho\sqrt{1-\rho^2}/8$. Reflection kills the remaining component.

The interaction in \eqref{rule} is odd in $y$, so its coefficient in
$2D_P(-Y_j)-D_P(Y_j)$ is $-3$. Summing multiplies $k$ by $S$ and
therefore removes the sign pattern. The term in $\hat y$ cancels in
each difference. Since $W\cdot P=w\cdot F/8$, \eqref{moment} gives
\begin{align*}
 T(P)&=\tfrac38 w\cdot\big[c(\hat x_1-e)-L(\hat x_1)+L(e)\big]\\
 &=\frac{3t^2}{8\sqrt{1+t^2}}\left(c-\frac{3+1/(1+t^2)}8\right).
\end{align*}
At $t=1/7$ the bracket equals $198/400-199/400=-1/400$.
\end{proof}
We can now also compute the two means from Section~\ref{guide-test}.
Average $D_P(\pm Y_j)/t$ over the three reports. Only the interaction
changes sign under reversal. By \eqref{moment} the two mean responses are
\[
  \frac{1}{8\sqrt{50}}\left(c\pm\frac{199}{3\cdot400}\right)
   = \frac{594\pm199}{9600\sqrt{50}}.
\]
The ratio $793/395>2$ rules out mixtures by Lemma~\ref{test}. Lemma~\ref{hull} gives the closed convex hull assertion
of Theorem~\ref{four}. It remains to prove that the rule is strictly
strategy-proof.

\subsection{The rule is strictly strategy-proof}\label{guide-truth}

We first confirm that the rule does reward a lie on some individual
comparisons, so that truthfulness cannot be proved one comparison at a time.
Consider the move $z=b$.
The majority sign is negative and the vertical coordinate is zero.
Suppose both voters like the move. A truthful yes from voter~1 gives
a score of $1.98-1=0.98$. A false no gives $0+1=1$. So she would
prefer to vote no on this comparison. The same incentive persists for
nearby directions. If she could vote separately on each comparison, she
could profit by lying just on that patch of the sphere.

\paragraph{Which votes can a lie reverse?}
The voter reports four utilities. Changing the direction of her report
rotates the hemisphere of moves she says she likes. She must reverse
every comparison in the two regions swept out by its boundary. The
gains from some reversals have to be weighed against losses from others.

\begin{center}
\begin{minipage}[t]{.47\linewidth}
\centering
\begin{tikzpicture}[scale=1.84,>=stealth]
 \fill[ochre!20] (0,0)--(90:1) arc (90:128:1)--cycle;
 \fill[ochre!20] (0,0)--(270:1) arc (270:308:1)--cycle;
 \draw[ink] (0,0) circle (1);
 \draw[ink,thick] (90:1)--(270:1);
 \draw[sea,thick,dashed] (128:1)--(308:1);
 \draw[->,ink,very thick] (0,0)--(0:.83) node[above left,inner sep=3pt] {$x$};
 \draw[->,sea,very thick] (0,0)--(38:.83) node[above left,inner sep=2pt] {$r$};
 \fill[ink] (0,0) circle (.028);
\end{tikzpicture}\par
\small\textbf{A change of report.} Looking along the axis of rotation,
the solid and dashed diameters bound the hemispheres for truth $x$ and
report $r$. Votes flip in the shaded regions.
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}
\centering
\begin{tikzpicture}[scale=1.84]
 \draw[ink!50,densely dashed] (0:1)--(180:1);
 \foreach \a in {0,120,240}{
   \draw[line width=3pt,ochre!82] (\a-30:1) arc (\a-30:\a+30:1);
   \draw[line width=3pt,sea] (\a+30:1) arc (\a+30:\a+90:1);
   \node[ochre] at (\a+12:.73) {$\boldsymbol{-}$};
   \node[sea] at (\a+72:.73) {$\boldsymbol{+}$};
 }
 \foreach \a in {30,90,...,330} \draw[white,thick] (\a:.935)--(\a:1.05);
 \draw[ink,line width=1.5pt] (0:1.14) arc (0:180:1.14);
 \draw[ink,thick] (0:1.08)--(0:1.2) (180:1.08)--(180:1.2);
\end{tikzpicture}\par
\small\textbf{A horizontal boundary.} The outer arc marks the moves
voter~2 likes. It includes a whole positive sector and a whole negative
one. The signs show $S(z)$.
\end{minipage}
\end{center}

\paragraph{The cost of a lie.}
For each comparison that flips, the contribution to voter~1's loss is
proportional to the strength of her preference for the move times
\[
                  0.99+(1-(e\cdot z)^2)S(z)\,s_2 .
\]
This factor can be as low as $-0.01$. Consider first a tiny rotation.
Only comparisons close to the boundary circle can flip. Why is the
weighted average over the circle positive?

On a steeply tilted circle, the factor $1-(e\cdot z)^2$ weakens the
interaction away from the horizontal plane. On a nearly horizontal circle
the majority sign alternates six times. If voter~2 strictly likes some
move on this circle, her sign changes only twice. The signs must then
agree on a substantial arc. We must check that this arc receives enough
weight even if the rotation barely moves it.

\paragraph{The utility from honesty.}
Fix $y\ne0$. The expected utility of a voter with reduced utility $x$
who reports a vector with reduced utility $r$ is a constant plus
$x\cdot F(r,y)/8$. To pass from small rotations to arbitrary deviations
we study the utility obtained from truthful reporting. In reduced
coordinates, and omitting the constant and scale factor, this is
\[
 h_y(X)=c\|X\|+c X\cdot\hat y+
 \int_{\sph^2}|X\cdot z|\,k(z)\sgn(y\cdot z)\dd\sigma(z).
\]
Thus $h_y(X)=X\cdot F(X,y)$ for $X\ne0$. This function is continuous,
positively homogeneous of degree one and has gradient $F(X,y)$ there,
by dominated differentiation off the null equator. The payoff from
reporting $r$ in these units is $X\cdot F(r,y)$, the tangent plane
to $h_y$ at $r$. Convexity would put this plane below $h_y$. To get
a \emph{strict} incentive away from the true direction, we will prove
that $h_y-\eta\|\cdot\|$ is convex for $\eta=1/250$.

\paragraph{The second derivative.}
Suppose $X$ lies off the four axes spanned by $y,a_0,a_1,a_2$.
Put $x=\hat X$ and let $\tau_x$ denote uniform probability on the unit
circle in $x^\perp$. For a direction $v$ write $v_\perp=v-(v\cdot x)x$ and
$q=v_\perp/\|v_\perp\|$ if $v_\perp\ne0$. Then
\begin{equation}\label{strip}
 \partial_v^2 h_y(X)=\frac{\|v_\perp\|^2}{\|X\|}
 \left(c+\int_{x^\perp\cap\sph^2}
 (q\cdot z)^2 k(z)\sgn(y\cdot z)\dd\tau_x(z)\right).
\end{equation}
This formula expresses the linking of incentives described in
Section~\ref{sec:transition}. To obtain the bracket, multiply the loss
factor above by $(q\cdot z)^2$ and average over the circle. The squared
projection has mean $1/2$, and $0.99/2=c$.
When $v_\perp=0$ the derivative is zero and any unit $q\perp x$ will do.

To verify \eqref{strip}, write $z=sx+\sqrt{1-s^2}\,a$ with measure
$ds\,d\tau_x(a)/2$. For small $|h|$ the factor
$\sgn((X+hv)\cdot z)$ in the first derivative jumps from $-1$ to $1$ at
\[
 s=-\frac{h(v\cdot a)}{\sqrt{(\|X\|+h v\cdot x)^2+h^2(v\cdot a)^2}}
   =-\frac{h(v\cdot a)}{\|X\|}+O(h^2).
\]
Call this threshold $s_h(a)$ and write $B(z)=(v\cdot z)k(z)\sgn(y\cdot z)$.
The jump cancels the factor $1/2$ in the measure. Thus the change in
the integral part of the first derivative, divided by $h$, is exactly
\[
 \int\frac{-s_h(a)}{h}\int_0^1
 B\big(\lambda s_h(a)x+\sqrt{1-\lambda^2 s_h(a)^2}\,a\big)
 \dd\lambda\dd\tau_x(a).
\]
The expansion is uniform in $a$, and $B$ is continuous at all but finitely
many points of the circle by the exclusions on $X$. Dominated convergence
gives \eqref{strip}, using $v\cdot a=v_\perp\cdot a$.

\paragraph{Bounding the circle integral.}
Write $I$ for the integral in \eqref{strip} and
$R=\|\operatorname{proj}_{x^\perp}e\|$. Suppose first that the circle is
steep, with $R\ge1/2$. Then
\[
 I\ge-\int(q\cdot z)^2\big(1-(e\cdot z)^2\big)\dd\tau_x(z)
 \ge-\tfrac12+\tfrac{R^2}{8}\ge-\tfrac{15}{32}.
\]
Indeed, two unit directions at angle $\alpha$ in this plane give a mean
product of squared projections $(1+2\cos^2\alpha)/8$, by the double-angle
formula. Thus $c+I>\eta$.

If $R<1/2$, the circle is nearly horizontal. Projection onto the horizontal
plane has singular values $1$ and $|x\cdot e|>\sqrt3/2$. In circle angle
the projected azimuth moves monotonically at speed at most $1/|x\cdot e|$.
Indeed its absolute derivative is the absolute determinant of the projection
divided by the squared projected length. Hence each of the six arcs of
alternating sign of $S$ has length at least $|x\cdot e|\pi/3>\pi/4$.

The positive semicircle of $y\cdot z$ contains at least two consecutive
complete arcs, up to endpoints. To see this, the six boundary points
come in three antipodal pairs. A semicircle starting inside an arc thus
ends inside the opposite arc, and one starting at a boundary covers three
whole arcs. In particular there is a subarc $A$ of length $\pi/4$ on which
$S(z)\sgn(y\cdot z)=1$ almost everywhere. On the entire circle,
$1-(e\cdot z)^2\ge 1-R^2>3/4$.

The smallest integral of a squared cosine over an arc of length $\ell$
with $0<\ell\le\pi$ occurs when the arc is centered at a zero. Consequently
\[
 \int_A(q\cdot z)^2\dd\tau_x(z)
 \ \ge\ \frac{1}{2\pi}\int_{-\pi/8}^{\pi/8}\sin^2 s\dd s
 =\frac{\pi/4-\sin(\pi/4)}{4\pi}.
\]
Bound the integrand below by $-(q\cdot z)^2$ off $A$. On $A$ it is at
least $\frac34(q\cdot z)^2$, which exceeds this bound by more than
$\frac32(q\cdot z)^2$. Since the mean squared projection is $1/2$, we
obtain
\[
 c+I\ \ge\ \frac{99}{200}-\frac12+
 \frac32\,\frac{\pi/4-\sin(\pi/4)}{4\pi}
 \ \ge\ \frac1{250}=\eta .
\]
The last step follows from $\pi>3.14$ and $\sqrt2<1.415$.

\paragraph{From curvature to incentives.}
By \eqref{strip}, $h_y-\eta\|\cdot\|$ is convex on every line disjoint
from the four axes. For any fixed direction, the starting points of lines
meeting an axis lie in the span of that direction and the axis, a proper
subspace of $\R^3$. Thus every line is a limit of parallel lines avoiding
all four axes. Continuity extends convexity to every line.

Apply the supporting-plane inequality at the reported $r\ne0$ and use
$h_y(X)=X\cdot F(X,y)$ for $X\ne0$. The true $x\ne0$ gives
\[
 \frac{x\cdot F(x,y)-x\cdot F(r,y)}{8}
 \ \ge\ \frac{\|x\|}{2000}\big(1-\hat x\cdot\hat r\big).
\]
This is strictly positive unless $r$ is a positive multiple of $x$,
equivalently unless the original reports differ by a positive affine
transformation. Symmetry gives the same conclusion for the second
voter, completing the proof of Theorem~\ref{four}.\hfill$\square$

\subsection{A decomposition into straightforward components}\label{structural}

The distinction between the two decompositions in Theorem~\ref{main}
also matters for the counterexample. We give a decomposition into
unilateral rules and pure duples, as in Hylland's description.
In addition, each component admits dominant reports, which may
differ from the truth.

\begin{proposition}[Straightforward components]\label{eight}
The rule $P$ of Theorem~\ref{four} is a probability mixture of at most
two unilateral rules and at most six pure duples. Each component is
straightforward. Agreement holds at every profile.
\end{proposition}
\begin{proof}
The idea is the following. In the formula~\eqref{rule} some scores decrease slightly when a voter
changes her answer from no to yes. For instance, $k(b)=-1$, so when
the other answer is yes the score changes by $2(0.99-1)=-0.02$.
The change is negative on a neighborhood of $b$ as well. A coefficient of 1 in place of $0.99$ would make
every comparison monotone. Let us make this change and compensate
for it by giving each voter a small chance to choose a lottery
on her own, with the incentive to report her preferences backwards.

With the notation of~\eqref{rule}, put
\[
 R=J\int_{\sph^2}z\big(s_1+s_2+k(z)s_1s_2\big)\dd\sigma(z)
   =J\left(F(x,y)+\frac{\hat x+\hat y}{200}\right).
\]
Here $s_1=\sgn(x\cdot z)$ and $s_2=\sgn(y\cdot z)$.
The score inside the parentheses in the integral is nondecreasing
in each sign, since $|k(z)|\le1$.

Give each voter weight $1/20$ on a unilateral rule. For voter~1
the lottery is
\[
                   \tfrac14\one-\tfrac1{80}J\hat x
\]
and similarly for voter~2. Its coordinates are positive and sum
to one. The variable part of voter~1's utility, at true reduced
utility $x$ and reported reduced utility $r$, is $-x\cdot\hat r/80$.
Reporting the negative of her utility vector is dominant. Reporting
truthfully is strictly worse.

Give each of the six unordered pairs $\{j,l\}$ weight $3/20$.
Within this component give $j$ probability
\[
                  \tfrac12+\tfrac5{24}(R_j-R_l)
\]
and $l$ the remaining probability. These probabilities are well
defined. The score has absolute value at most 3, and the difference
of two rows of $J$ has length $\sqrt2$. Since $\E|q\cdot z|=1/2$ for a
unit vector $q$, we have $|R_j-R_l|\le3\sqrt2/2<12/5$. To maximize the
probability of $j$, report $e_j-e_l$. Indeed, at each $z$ this casts the
favorable sign for the difference $(Jz)_j-(Jz)_l$ in the integral,
whatever the other ballot. Reversing this report maximizes the
probability of $l$. A voter indifferent between $j$ and $l$ can report
anything.

The weights sum to one. Since the coordinates of $R$ sum to zero,
the three pairs involving $j$ contribute
\[
 \frac9{40}+\frac1{32}\sum_{l\ne j}(R_j-R_l)
       =\frac9{40}+\frac18 R_j .
\]
Adding the unilateral terms gives precisely~\eqref{rule}.
\end{proof}

The same calculation also permits truthful votes between lotteries
in place of the six pure duples. Keep the two unilateral terms and
use the monotone score in the integral defining $R$. Translate
each segment by its coordinatewise minima as in Section~\ref{lottery}.
The deduction from $9/40$ in coordinate $j$ is at most
$3\E|(Jz)_j|/8=3\sqrt3/32<9/40$. The remaining constant is
nonnegative, so normalization gives the assertion. These truthful
votes together receive weight $9/10$.

Thus the example falls outside the mixtures of Theorem~\ref{four} only
because its two unilateral terms, which have total weight $1/10$, ask
the voters to lie. Whether every strategy-proof rule for four or more
alternatives agrees almost everywhere with a mixture of straightforward
unilateral rules and pure duples is left open.

\subsection{More voters and alternatives}\label{extension}

For more voters one can average over pairs. For more alternatives
one could simply ignore the extra alternatives, but that would sacrifice
strict incentives. We give a construction that preserves all the
qualitative properties of the example.

\begin{corollary}[More voters and alternatives]\label{many}
For every $m\ge4$ and $n\ge2$ there is a continuous anonymous strictly
strategy-proof rule on $\U_m^n$ giving every alternative probability
greater than $1/(2m)$. For every dense $D\subseteq\U_m$ and dense
$E\subseteq D^n$, its restriction to $E$ lies outside the pointwise
closed convex hull of the restrictions of $\mathcal K(D,n)$.
\end{corollary}
\begin{proof}
We reduce a ballot on $m$ alternatives to one on four alternatives.
The reduction is random so that a voter cannot safely misreport
even the scores of the extra alternatives. But we arrange that
on the twelve profiles used in the test there is no randomness
at all in the reduced ballots.

\emph{The construction.}
Number the alternatives from 1 to $m$. Draw the entries $g_{jk}$,
$1\le j\le4<k\le m$, independently and uniformly from $(-1,1)$.
Define the linear map $A=A_g$ by
\[
                (Au)_j=u_j+\sum_{k>4}g_{jk}(u_k-u_1).
\]
For a pair of reports $u,v$ let $p=P(Au,Av)$, replacing any constant
reduced ballot by a fixed nonconstant one. Form the zero-sum change
in probabilities $A^\Tr p-e_1$. Indeed $A\one=\one$, and
\[
             u\cdot(A^\Tr p-e_1)=(Au)\cdot p-u_1.
\]
Write $D(u,v)$ for the expected change. Each coordinate has absolute
value at most $2+2m$, since each entry of $g$ has magnitude at most
one. Use the rule
\begin{equation}\label{large}
 \frac1m\one+\eta\sum_{i\ne l}D(u_i,u_l),
 \qquad
 \eta=\frac1{2m(1+n^2(2+2m))}.
\end{equation}
The sum runs over ordered pairs. This rule is anonymous and gives
each alternative probability greater than $1/(2m)$. The utility
identity proves truthfulness for each term. At a constant true
reduction the voter is indifferent. For a fixed nonconstant ballot
the reduction is almost surely nonconstant. Indeed, if some extra
score differs from $u_1$, even equality of the first two reduced
scores imposes a nontrivial affine equation on the draw. Otherwise
the four original scores are retained, and they are not all equal.
Continuity now follows by dominated convergence.

\emph{Strictness.}
Suppose a deviation from $u$ to $r$ incurs no loss. It must incur
no loss for almost every draw in any term involving the voter.
By Theorem~\ref{four}, $Ar$ is then a positive affine transformation
of $Au$ almost surely. Choose a draw with this property, with $Au$
nonconstant, for which the same properties hold after increasing
any single entry by $1/4$. Such a draw exists inside the cube of
radius $1/2$, since finitely many translates of null sets are null.
Write $Ar=\alpha Au+\beta\one$ at this draw. Two rows with distinct
reduced scores of $u$ determine $\alpha,\beta$. Changing any entry
in a third row therefore leaves $\alpha,\beta$ unchanged. Subtracting
the two equations in that row gives
$r_k-r_1=\alpha(u_k-u_1)$ for every $k>4$. Substitution in the original
four rows gives $r_j=\alpha u_j+\beta$ for $j\le4$, hence for all
$j$. This proves strictness.

\emph{The test.}
Extend each of the twelve test ballots by repeating its first score
on every extra alternative. This linear extension preserves all the
relations among the test ballots, and $A$ recovers the original
ballot for every draw. Repeat the second voter's ballot for everyone
except voter~1. Pairs omitting voter~1 have no effect on the test.
In each of the $2(n-1)$ remaining pairs the utility identity recovers
the original test, since its constant term cancels in taking
differences. Thus the new test value is exactly $2(n-1)\eta$ times
the strictly negative value in Lemma~\ref{value}.
Lemmas~\ref{test} and~\ref{hull} finish the proof.
\end{proof}

For two alternatives the whole simplex is a segment. On strict
comparisons, the argument in Lemma~\ref{test} makes every truthful
rule a lottery vote. With one voter every rule is unilateral.
Thus the first failure of the almost-everywhere representation by
truthful menus and lottery votes occurs at two voters and four
alternatives.

\section{Approximate random dictatorship}\label{sec:approx-hylland}

We now turn to Hylland's conjecture on approximate random dictatorship.
If Pareto efficiency and strategy-proofness are required only up to
a small error, how much can the outcome differ from that of a random
dictatorship?

A dictatorship for voter $i$ always selects a lottery supported on
$i$'s favorite alternatives. At ties the lottery may depend on the
other ballots. A \emph{random dictatorship} is a fixed probability
mixture of dictatorships. Write $\mathcal R$ for this class.
Following Hylland~\cite[pp.~9--12, 16]{H}, say that $a$ dominates
$b$ if every voter strictly prefers $a$ to $b$. A lottery is \emph{ex post
Pareto efficient} if it gives zero probability to every dominated
alternative. It is \emph{ex ante Pareto efficient} if no other lottery
makes every voter strictly better off. For at least three alternatives
his Theorem~1 implies membership in $\mathcal R$ under strategy-proofness
and ex post efficiency. His Theorem~2 implies dictatorship by a fixed
voter under strategy-proofness and ex ante efficiency.

For a ballot $u$ put $\rho(u)=\max_j u_j-\min_j u_j$. A rule is
\emph{$\eps$-strategy-proof} if every deviation gain is at most
$\eps\rho(u)$ for a voter of type $u$. The \emph{ex post $\eps$-Pareto}
condition requires the selected lottery to be within $\ell^1$ distance
$\eps$ of an ex post efficient lottery at each profile. The \emph{ex ante
$\eps$-Pareto} condition is defined in the same way from ex ante
efficiency. These lead to two separate stability statements.

\begin{enumerate}
\item Hylland~\cite[p.~52]{H} conjectured that for fixed $n$ and $m\ge3$ there is a
constant $M$ such that $\eps$-strategy-proofness and the ex post
$\eps$-Pareto condition imply the existence of $R\in\mathcal R$ with
\[
   \sup_u\|F(u)-R(u)\|_1\le M\eps .
\]
\item For Theorem~2 he suggested an analogous assertion, with the ex ante
$\eps$-Pareto condition in the hypothesis and a dictatorship of a fixed
voter in the conclusion.
\end{enumerate}

We first give a direct counterexample to both assertions and then
explain the connection with Schummer's example.

\begin{theorem}[Approximate random dictatorship]\label{approx}
For every $\eps>0$ there is an $\eps$-strategy-proof rule $F_\eps$
for two voters and three alternatives, defined on all real reports,
that is ex ante Pareto efficient and satisfies
\[
 \inf_{R\in\mathcal R}\ \sup_{u,v}
       \|F_\eps(u,v)-R(u,v)\|_1=2 .
\]
A single profile with strict rankings witnesses the distance for
every $R$. The result holds also when reports must be nonconstant.
\end{theorem}

\begin{proof}
Give voter~1 a guarantee of nearly her maximum utility and let voter~2
choose her favorite lottery among those meeting the guarantee.
More precisely, set $\delta=\min\{\eps,1/4\}$. For reports $u,v$,
maximize $v\cdot p$ over $p\in\Delta_3$ subject to
\[
 u\cdot p\ \ge\ \max_j u_j-\delta\rho(u).
\]
Among maximizers, maximize $u\cdot p$, then minimize $\|p\|^2$.
The feasible set is compact and convex and contains a favorite of
voter~1. Strict convexity of the last objective gives a unique lottery
even for constant ballots.

\emph{Incentives.}
Voter~2 faces a fixed menu, given voter~1's report, and has nothing to
gain from lying. Voter~1 can gain at most $\delta\rho(u)$
by misreporting, since even her best alternative would improve her
utility by at most that amount.

\emph{Efficiency.}
A lottery weakly improving both voters'
utilities would remain feasible. A strict improvement for voter~2
contradicts the first maximization and a strict improvement for voter~1
alone contradicts the second. This proves even the stronger version
of ex ante efficiency that rules out either kind of improvement.
In particular, moving any positive mass from a unanimously dominated
alternative to its dominator is impossible. Ex post efficiency holds
exactly.

\emph{Distance.}
Consider the strict profile
\[
 u=(1,1-\delta,0),\qquad v=(0,1/2,1).
\]
The guarantee is equivalent to $\delta p_a\ge(1-\delta)p_c$.
Since $\delta<1/2$, we have
\[
 v\cdot p=\tfrac12+\tfrac12(p_c-p_a)<\tfrac12
 \qquad\text{for every feasible }p\ne e_b .
\]
The lottery $e_b$ is feasible and gives voter~2 utility $1/2$.
Thus $F_\eps(u,v)=e_b$. Every random dictatorship chooses a lottery
supported on $a,c$, at distance two from $e_b$. No two lotteries are at a
larger distance. All the properties are preserved when we restrict the
rule to nonconstant reports.
\end{proof}

To see that this refutes both statements, note that exact ex ante
efficiency implies both approximate Pareto conditions, and that a fixed
dictatorship is a special case of a random dictatorship. Thus even a
uniform bound tending to zero with $\eps$, at whatever rate, fails in both
cases.

At the witnessing profile, replacing $a$ by $b$ costs the first voter only
$\delta$ units of utility. This small loss allows the second voter to
change the outcome from one pure alternative to another. As $\eps$ goes to
zero the witnessing profiles approach a tie. The conjectured bound has to
hold at every profile, including these near ties. The theorem does not
rule out a version of stability that excludes profiles near ties or
measures the distance on average.

\paragraph{Schummer's example.}
We now show that an earlier example of Schummer also refutes both
assertions. Schummer~\cite[Sections~8.1--8.2, Example~3]{Sch} asks how far one
must move the truthful lottery to give a voter at least as much
utility as she would obtain by misreporting. Since this condition differs
from Hylland's, we check Hylland's utility bound directly.

Fix $0<\gamma<1/3$. When voter~1 has a unique favorite, name the
alternatives $a,b,c$ in her order of preference, breaking a tie at the
bottom by a fixed order. Normalize her utilities to $u=(1,1-d,0)$
with $0<d\le1$. Put $t=\gamma(1+d)$ and $k=\min\{1-\gamma,t/d\}$.
For a strict ranking by voter~1, Schummer's rule~\cite[pp.~25--26 and
formulas on p.~35]{Sch} chooses the first efficient lottery in the list
\[
           p=(1-k,k,0),\qquad q=(1-t,0,t),\qquad e_a .
\]
We use the same formula for a tie at the bottom.
Here efficiency rules out a weak improvement for both voters with
a strict improvement for at least one. The last lottery is efficient since $a$ is
voter~1's unique favorite. To complete the rule when voter~1 has several favorites,
let voter~2 choose among them, breaking any remaining tie by a fixed
order.

When voter~1 has a unique favorite, her loss is at most
$t\le2\gamma$ since $kd\le t$. At a tie for first place she loses nothing and voter~2
chooses from a fixed set. It remains to check voter~2 when voter~1
has a unique favorite. A constant utility gives no incentive to deviate, so normalize
voter~2's utility $v$ to unit range. Only the choice among the three
lotteries can depend on her report, and $|v\cdot q-v_a|\le t$.
If $p$ is chosen, efficiency gives $v\cdot p\ge v_a$, so she can
gain at most $t$.

If $p$ is passed over, we claim that $v\cdot p\le\max\{v_a,v\cdot q\}$.
Otherwise $k(v_b-v_a)>\max\{0,t(v_c-v_a)\}$ and $kd\le t$ would give
\[
          \frac{v_b-v_a}{d}>\max\{0,v_c-v_a\}.
\]
A lottery $r$ gives voter~1 at least as much as $p$ precisely when
$d r_b+r_c\le dk$. Per unit of loss to voter~1, moving probability
from $a$ to $b$ would then give voter~2 a strictly greater gain than
moving it to $c$. Since this gain is positive, $p$ would uniquely
maximize $v\cdot r$ under the constraint and hence be efficient.
This proves the claim. Voter~2 can thus gain at most $t$ in this
case too, so the rule is $2\gamma$-strategy-proof.

Take $d=\gamma/4$ and $v=(0,1/2,1)$. Then $k=1-\gamma$ and
$(v_b-v_a)/d=2/\gamma>1=v_c-v_a$. Thus $p=(\gamma,1-\gamma,0)$
is efficient and the rule chooses it.
Every random dictatorship puts all its probability on $a,c$ here,
at distance at least $2(1-\gamma)$ from $p$. A dictatorship of voter~1 with the same convention at ties attains
this bound at the given profile. Its distance is at most $2(1-\gamma)$
everywhere, since every lottery in the list assigns probability
at least $\gamma$ to $a$.
Letting $\gamma$ tend to zero refutes both stability assertions.

\section{Formal verification}\label{sec:lean}

The proofs in this paper are meant to be read and checked in the usual
way. In addition, a companion development contains Lean~4 proofs of
all nine numbered results and of the local separability assertion in
Appendix~\ref{local}. This section is a guide to the formal statements and
is not needed for reading the rest of the paper.

\paragraph{Three alternatives.}
For Theorem~\ref{main}, \texttt{LocalVote.theorem1\_full} gives both
representations for the same rule, the exceptional directions,
and agreement at continuity points. It makes no measurability assumption
on the given rule. The lottery votes in the formal statement use only
whether a voter strictly prefers the first endpoint, which is a special
case of our definition. The slope calculation of Lemma~\ref{cells} is
\texttt{LocalVote.lemma2}, and the identity in Appendix~\ref{local} is
\texttt{LocalVote.rectangle\_identity}.

\paragraph{Four or more alternatives.}
For Theorem~\ref{four}, \texttt{FourVote.theorem3} gives the
counterexample on dense domains, including the pointwise closure.
The development constructs the spherical probability law, proves the
curvature inequality, and evaluates the test for the same rule.
Lemma~\ref{test} is \texttt{Multi.twelve\_nonneg\_dense}, and
Lemma~\ref{hull} is \texttt{Multi.lemma5}. The exact value in
Lemma~\ref{value} is \texttt{FourVote.lemma6}, and the two mean responses
and their ratio are in \texttt{FourVote.responses}.
Proposition~\ref{eight} is \texttt{FourVote.example\_eight}. The variant
with truthful lottery votes described after it is
\texttt{FourVote.example\_split\_votes}. Corollary~\ref{many}, for
arbitrary dense domains, is \texttt{Multi.relative\_corollary8}.

\paragraph{Approximate random dictatorship.}
For Theorem~\ref{approx}, \texttt{Stability.theorem9} gives a single
strict profile at each tolerance that works against all random
dictatorships on either domain. The declaration
\texttt{Stability.conjectures\_false} states the two refutations
separately, on both domains.

For Schummer's example, \texttt{Stability.Schummer.sharp} proves
the incentive and efficiency claims for the rule completed at ties.
It also gives the exact uniform distance $2(1-\gamma)$ from the
nearest random dictatorship. The declaration
\texttt{Stability.Schummer.refutes} derives both refutations from
this example alone.

\paragraph{Scope of the verification.}
The companion also verifies the tie example after Theorem~\ref{main}
and the segment criterion at the start of the proof of Lemma~\ref{test}.
The informal discussion in Section~\ref{sec:transition} and the historical
attributions are outside the formalization. The individual decimal responses
in Section~\ref{guide-test} are numerical illustrations. Their means are
roundings of exact values proved in Lean. The companion includes a theorem
index and a script checking the proofs and their use of only the standard
axioms of Lean.

\section*{Acknowledgment}

The author used OpenAI Codex with gpt-6.3-Astra to explore the problem,
develop and check proofs, formalize the results in Lean, search the
literature, run numerical checks, and draft and edit the paper.
Anthropic's Claude Opus helped reorganize and rewrite the exposition
and checked selected arguments.
The author has checked only some of the proofs in detail. All numbered
results have been verified in Lean.

\appendix
\section{Hylland's local separability assertion}\label{local}

For three alternatives, Hylland~\cite[p.~32]{H} states the following
local property of every strategy-proof rule. Fix the reports of all
voters except $i,j$ arbitrarily. Suppose each of these two voters moves
along a continuous path of nonconstant reports and no direction on one
path is equal or opposite to any direction on the other. If the endpoints
of their paths are $u,u'$ and $v,v'$ respectively, then
\[
 F(u',v)-F(u,v)=F(u',v')-F(u,v').
\]
Thus the change in outcome due to voter $i$ is the same at either
endpoint of voter $j$'s path. In a related planar model, Chen and Wang~\cite[Sections~B.2 and~B.4]{CWfrontier}
derive additivity almost everywhere on each strip of nonparallel directions.
They recover pointwise equality there using strict convexity of the feasible
set and unanimity at equal reports. We prove the endpoint identity needed
for Lemma~\ref{cells} without either assumption.

The idea is as follows. When one voter changes her ballot a little, the
lottery moves almost perpendicularly to her direction. The combined effect
of two small changes must therefore be almost perpendicular to two
different directions in a plane, which leaves it almost no room. We
divide the two paths into small steps and show that the combined effects
add up to zero.

In this appendix we use angles. Subtract the mean from
each report and take orthonormal coordinates in the plane of zero-sum
vectors. Write $x(t)=(\cos t,\sin t)$ for a unit direction and
$v(t)=(-\sin t,\cos t)$ for the perpendicular unit vector.

\paragraph{A bound on movement.}
For a change from angle $a$ to $b$ with $0<b-a<\pi$, the lottery
increment $d$ satisfies $x(a)\cdot d\le0\le x(b)\cdot d$.
Consequently $|x(a)\cdot d|\le (b-a)|d|$, and likewise
$|x(b)\cdot d|\le(b-a)|d|$. Also $d$ lies in the cone
swept out by $v$ along that arc. On an arc of length $L<\pi$ with
midpoint $c$, every forward increment therefore satisfies
$v(c)\cdot d\ge\cos(L/2)|d|$. Two lotteries are at Euclidean distance at
most $2$. Summing shows that any increasing list
of distinct angles has total variation at most $2/\cos(L/2)$,
uniformly in all other reports.

\paragraph{Adding the small rectangles.}
The two compact connected path images in direction space are contained
in arcs $I,J$ of length below $\pi$, separated even after a half-turn.
Indeed, each path avoids a fixed antipodal pair on the other, and the
images are compact. We may enlarge the arcs slightly without losing
these properties.

If the two endpoint reports of a path have the same direction, choose an
auxiliary report with a nearby direction in the enlarged arc and split the
change into two. The identities for the two parts add up to the desired
one. It thus suffices to treat endpoints with distinct directions.
Exchanging $u$ and $u'$ changes the sign of both sides of the identity,
and exchanging $v$ and $v'$ exchanges the two sides. We can therefore
assume that the angle increases from the first endpoint to the second for
both voters.

Use grids of mesh at most $h$ between the respective
endpoints, in increasing order. Write their angles as $a_k,b_l$.
Keep the actual endpoint reports and choose any representatives inside.
Let $F_{kl}$ be the lottery on this grid, and let $\Delta_k,\Delta_l$
be forward differences. On $I\times J$ write $P,Q$ for the dual basis
to $x(a),x(b)$ in the plane, so that every vector $d$ in the plane is
$P\,(x(a)\cdot d)+Q\,(x(b)\cdot d)$. Both vectors and their first
derivatives are bounded by separation. Put
$W_{kl}=\Delta_l\Delta_k F_{kl}$. Then
\[
 W_{kl}=P_{kl}\Delta_l E_{kl}+Q_{kl}\Delta_k L_{kl},
 \quad E_{kl}=x(a_k)\cdot\Delta_k F_{kl},\quad
 L_{kl}=x(b_l)\cdot\Delta_l F_{kl}.
\]
For every $l$, $\sum_k|E_{kl}|\le Ch$ by the two bounds above.
Summation by parts in $l$ thus bounds the norm of the sum of all first
terms by
\[
 Ch\big(2\sup |P|+|J|\sup|\partial_b P|\big).
\]
The two endpoint columns give the first summand. In the
interior the successive differences of $P$ are bounded by the
corresponding grid lengths times $\sup|\partial_b P|$, giving the
second summand. The other terms obey the analogous bound.
The sum of the $W_{kl}$ is the alternating difference of the original
four lotteries, independent of the mesh. Letting $h$ tend to zero
proves that it vanishes.\hfill$\square$

\end{document}